\documentclass[11pt, letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage[shortlabels]{enumitem}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev,nosort]{cleveref}
\crefformat{equation}{(#2#1#3)}
\crefmultiformat{equation}
  {(#2#1#3)}
  { and~(#2#1#3)}
  {,~(#2#1#3)}
  {, and~(#2#1#3)}
\crefrangeformat{equation}
  {(#3#1#4)--(#5#2#6)}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{plain}
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{proposition}[definition]{Proposition}
\newtheorem{lemma}[definition]{Lemma}
\newtheorem{claim}[definition]{Claim}

\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{observation}{Observation}{Observations}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}

\def \ce {\coloneqq}

\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\def \eps {\varepsilon}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\GG}{\mathcal G}
\newcommand{\Id}{\mathrm{Id}}
\definecolor{sea}{HTML}{007269}
\definecolor{ink}{HTML}{15293A}
\definecolor{coral}{HTML}{A34525}
\definecolor{light}{HTML}{D4DFE4}
\title{Peaks and plateaus of inducibility profiles}
\author{
J\'ozsef Balogh\thanks{Department of Mathematics, University of Illinois Urbana-Champaign, Urbana, IL, USA, and Extremal Combinatorics and Probability Group (ECOPRO), Institute for Basic Science (IBS), Daejeon, South Korea. Email: \texttt{jobal@illinois.edu}. Supported by NSF grants RTG DMS-1937241, FRG DMS-2152488, 
UIUC  Campus Research Board Award RB26026,
the  Simons Collaboration grant SFI-MPS-TSM-00013107, and the Institute for Basic Science (IBS-R029-C4).}
\and
Bernard Lidick\'{y}\thanks{Department of Mathematics, Iowa State University, Ames, IA. E-mail: {\tt lidicky@iastate.edu}. Research of this author is supported in part by NSF FRG DMS-2152490  and DMS-2554129 and the Simons Foundation TSM-00013439.}
\and
Haoran Luo\thanks{Department of Mathematics, Statistics, and Computer Science, University of Illinois Chicago, IL USA. E-mail: {\tt haoranl8@uic.edu}.} 
}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a graph $F$, let $I_F(e)$ be the maximum limiting induced density of $F$ in graphs whose edge densities tend to $e$. Liu, Mubayi, and Reiher asked whether $I_F$ can attain its maximum at two distinct points, or even on a nondegenerate interval. We prove that for every integer $k \ge 2$, there is a connected graph $F$ for which the set of maximizing edge densities consists of exactly $k$ points in arithmetic progression. We also construct a connected graph for which this set is a finite union of nondegenerate closed intervals and a self-complementary graph with exactly five maximizing densities. Our examples are based on a $K_4$ with a private leaf at each vertex. In the basic construction, exchanging the clique and leaf weights at a maximum preserves the induced density but changes the edge density. To prove optimality, we show that every extremal graphon for a sufficiently large blow-up of a fixed graph with distinct neighborhoods and positive limiting class proportions is a blow-up of the same graph.

The results of this manuscript were obtained by Astra 6.3. It complements the authors' earlier (human-written) paper, which motivated us to post this draft.
\end{abstract}

\section{Introduction}\label{sec::intro}

For graphs $F$ and $G$ with $|V(G)| \ge |V(F)|$, let $p(F,G)$ be the probability that a uniformly chosen set of $|V(F)|$ vertices of $G$ induces a copy of $F$. For $|V(G)| \ge 2$, write $e(G) \ce p(K_2,G)$. For $e \in [0,1]$, the \emph{inducibility profile} $I_F(e)$ is the maximum of $\lim_{n\to\infty}p(F,G_n)$ over all sequences of graphs for which this limit exists, $|V(G_n)|\to\infty$, and $e(G_n)\to e$. The \emph{inducibility} of $F$ is $\ind(F) \ce \max_{e\in[0,1]} I_F(e)$. Let
\[
 \GG(F) \ce \{e\in[0,1] \mid I_F(e) = \ind(F)\}.
\]
In their study of the feasible region of induced graphs, Liu, Mubayi, and Reiher~\cite[Problems 7.1 and 7.2]{LMR} asked whether there exists a graph $F$ such that $|\GG(F)| \ge 2$ and whether $\GG(F)$ can contain a nondegenerate interval. They also asked whether $\GG(F) = \{1/2\}$ for every self-complementary graph $F$, see~\cite[Problem 7.4]{LMR}. Our first result answers all three questions.

\begin{theorem}\label[theorem]{thm::main}
The following statements hold.
\begin{enumerate}[(1)]
\item For every integer $k \ge 2$, there is a connected graph $F$ such that $\GG(F)$ consists of exactly $k$ points in arithmetic progression in $(0,1)$.
\item There is a connected graph $F$ such that $\GG(F)$ is a nonempty finite union of nondegenerate closed intervals.
\item There is a self-complementary graph $F$ such that $|\GG(F)| = 5$.
\end{enumerate}
\end{theorem}

Liu, Mubayi, and Reiher~\cite[Problem 7.3]{LMR} also asked about nontrivial local extrema of $I_F$. Balogh, Lidick\'y, and Luo~\cite[Theorem 7]{BLL} proved that $I_{K_t^-}$ has a strict nonglobal local maximum for $t \in \{5,8,11,\ldots,74\}$, where $K_t^-$ is obtained from $K_t$ by deleting an edge. We prove the following.

\begin{theorem}\label[theorem]{thm::local}
There is a connected graph $F$ such that $I_F$ has a strict local minimum between two consecutive global maxima. There is also a connected graph $H$ and a nondegenerate closed interval on which $I_H$ is constant, every point is a local maximum, and the common value is strictly less than $\ind(H)$.
\end{theorem}

Our proofs of \cref{thm::main,thm::local} do not require a computer. For the following explicit example, scalar inequalities give at least two maximizing densities. To show that there are exactly two, we use interval arithmetic.

\begin{theorem}\label[theorem]{thm::finite}
There is a connected graph $F$ on $380$ vertices with exactly two maximizing edge densities
\[
 e_- = 0.312468420391776\ldots \qquad\text{and}\qquad
 e_+ = 0.312469039770806\ldots .
\]
On $[e_-,e_+]$, the function $I_F$ is the maximum of two analytic functions which cross exactly once, at a strict local minimum.
\end{theorem}

\subsection{The construction}\label{subsec::base}

Let $B$ be the graph obtained from a clique on $a_1,\ldots,a_4$ by adding a private leaf $b_i$ at each $a_i$. Given positive integers $d$ and $m$ with $m \ge d$, let $F(d,m)$ be the blow-up of $B$ obtained by replacing each vertex by an independent set of the size given in \cref{fig::base}. All pairs of classes corresponding to edges of $B$ are complete, and all other pairs are empty. Let $N \ce 8m+4$ be the order of $F(d,m)$.

\begin{figure}[ht]
\centering
\begin{minipage}{.34\linewidth}\centering
\begin{tikzpicture}[scale=.84]
\foreach \i/\x/\y in {1/-1/1,2/1/1,3/1/-1,4/-1/-1}{
 \coordinate (a\i) at (.78*\x,.78*\y);
 \coordinate (b\i) at (1.55*\x,1.55*\y);
 \draw[ink,line width=.95pt] (a\i) -- (b\i);
 \node[ink] at (1.13*\x,.58*\y) {$a_{\i}$};
 \node[sea] at (1.95*\x,1.55*\y) {$b_{\i}$};}
\draw[ink,line width=1pt] (a1)--(a2)--(a3)--(a4)--cycle (a1)--(a3) (a2)--(a4);
\foreach \i in {1,...,4}{
\fill[ink] (a\i) circle (3.2pt);
\fill[sea] (b\i) circle (3.2pt);}
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.57\linewidth}\centering
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{ccccc}
\toprule
$i$&1&2&3&4\\\midrule
$a_i$&$m+1+d$&$m+1-d$&$m$&$m$\\
$b_i$&$m+1-d$&$m+1+d$&$m$&$m$\\\midrule
$a_i$ for $F(6,47)$&54&42&47&47\\
$b_i$ for $F(6,47)$&42&54&47&47\\\bottomrule
\end{tabular}
\end{minipage}
\caption{The graph $B$ and the class sizes of $F(d,m)$. The last two rows give the graph in \cref{thm::finite}.}\label{fig::base}
\end{figure}

Consider a blow-up of $B$ with class proportions $x_1,\ldots,x_4$ on the clique and $y_1,\ldots,y_4$ on the leaves. Exchanging the two rows of the table has the same effect as exchanging the first two columns. Since every permutation of the columns is an automorphism of $B$, the limiting induced density of $F(d,m)$ is unchanged when we exchange $x$ and $y$. On the other hand, if the two rows have equal total mass, the change in edge density is $\norm x^2-\norm y^2$. Here and throughout, $\norm{\cdot}$ denotes the Euclidean norm unless specified otherwise.

Unless stated otherwise, let $d$ be a sufficiently large multiple of three and let $F_d \ce F(d,4d^2/3-d)$. We prove that the extremal graphons for $F_d$ are exactly two weighted blow-ups of $B$, up to permutations of the columns. They are obtained from each other by exchanging the rows, and their edge densities differ (see \cref{fig::hosts}). The $+1$ in each of the first two columns of \cref{fig::base} is important. If we use $m+d$ and $m-d$ instead, the first-order equations force $x_i+y_i$ to be constant, and the two edge densities coincide.

The join of $k-1$ copies of $F_d$ gives \cref{thm::main}~(1). To obtain an interval, we add two nonadjacent vertices, one adjacent to all clique classes and the other to all leaf classes. In an extremal graphon each of the two new vertices can be replaced by another extremal graphon. At every stage we may independently exchange the two rows. Eventually, the choices available at later levels fill the gaps between consecutive sums at the current level.

\subsection{Outline of the proof}\label{subsec::outline}

Hatami, Hirst, and Norine~\cite[Theorem 3.2]{HHN} proved that for every fixed graph $G$ and all sufficiently large $h$, the inducibility of the balanced $h$-blow-up of $G$ is attained by a weighted blow-up of $G$.
Chen and Liu~\cite[Theorem 1.3]{CL} proved that for every fixed nonempty graph $G$, all sufficiently large $h$, and all sufficiently large host orders depending on $G$ and $h$, every graph maximizing the number of induced copies of the balanced $h$-blow-up of $G$ is a blow-up of $G$.
In our construction the proportions tend to $1/8$, but the differences between the class sizes determine the number of maximizing densities. We also need to describe all extremal graphons. In \cref{sec::reduction} we prove a reduction allowing unequal class sizes and both complete and independent classes. The same argument applies to finite hosts whose order divided by the target order tends to infinity.

In \cref{sec::two} we determine the optimal weights for $F_d$. We prove \cref{thm::main} in \cref{sec::products} and \cref{thm::local} in \cref{sec::fixed,sec::lower}. In \cref{sec::finite,sec::certificate} we give the quantitative estimates for \cref{thm::finite}.

\section{A reduction for large blow-ups}\label{sec::reduction}

A \emph{graphon} $W$ is a symmetric measurable function from $[0,1]^2$ to $[0,1]$. For each vertex $v$ of a graph $F$, choose a point $x_v$ independently and uniformly from $[0,1]$. Given the points, join each pair $u,v$ independently with probability $W(x_u,x_v)$. Write $T_F(W)$ for the probability of obtaining the prescribed labeled graph $F$ and $e(W) \ce \int W$. By the graph limit theorem of Lov\'asz and Szegedy~\cite[Theorem 2.2]{LS},
\begin{equation}\label{eq::graphon}
 I_F(e) = \frac{|V(F)|!}{|\Aut F|}\max_{e(W) = e}T_F(W).
\end{equation}
Indeed, taking a diagonal subsequence gives convergence of all homomorphism densities. The theorem represents their limits by a graphon and gives the converse realization. Inclusion-exclusion gives the corresponding statement for induced densities, and there are $|V(F)|!/|\Aut F|$ labelings. The same argument gives attainment when $e$ is restricted to a closed interval.

Let $A$ be a fixed symmetric $k\times k$ zero-one matrix with distinct rows. A \emph{blow-up} of $A$ has classes $V_1,\ldots,V_k$, where two distinct vertices in $V_i$ and $V_j$ are adjacent if and only if $A_{ij} = 1$. In particular, $V_i$ is complete if $A_{ii} = 1$ and independent otherwise. A blow-up of $A$ on $[0,1]$ is defined similarly using a measurable partition, up to null sets. Write $\Aut A$ for the permutations preserving all entries of $A$, including the diagonal.

\begin{proposition}\label[proposition]{pro::reduction}
Let $F$ be a blow-up of $A$ on $n$ vertices, where $n_i \ce |V_i|$ and $n_i/n\to\lambda_i > 0$ for every $i\in[k]$ as $n\to\infty$. Then, for all sufficiently large $n$, every graphon maximizing $T_F$ is a blow-up of $A$.
\end{proposition}

To use \cref{eq::graphon}, we first count the copies in a blow-up. If $n_i \ge 3$ for every $i$, a blow-up $U$ of $A$ with class measures $w_1,\ldots,w_k$ satisfies
\begin{equation}\label{eq::orb}
 T_F(U) = P_A(w) \ce \sum_{\sigma\in\Aut A}\prod_{i = 1}^k w_{\sigma(i)}^{n_i},
 \qquad e(U) = w^{\mathsf T}Aw.
\end{equation}
Indeed, two vertices from different classes of $F$ have a third vertex distinguishing them, since the rows are distinct. Hence, in a successful sample they cannot fall in the same part. Counting the parts shows that the assignment is a permutation. Testing all pairs, including those within each class, gives an automorphism.

\subsection{Fixing two vertices}\label{subsec::pair}

For the recursive constructions, allow a fixed number of additional classes of size one, called \emph{singletons}, and include them in $n$. In this setting $n_i/n\to\lambda_i > 0$ still holds for $i\in[k]$. Let $D$ be the full matrix, with $A$ on the first $k$ classes. Suppose that the rows of $D$ restricted to the first $k$ columns are distinct and that every $\sigma\in\Aut A$ extends to an automorphism of $D$. Such an extension is unique. We use the same notation for it. The diagonal entries for the singletons are zero. Write $h(v)$ for the class of $v$ in $F$.

For distinct vertices $u,v$ of $F$, let $t_{uv}(x,y)$ be the probability of passing all adjacency and nonadjacency tests except the one for $uv$, with $x_u = x$ and $x_v = y$. If this probability is large, the pair must have the correct labels up to an automorphism. The point of the next lemma is that the same partition works for every pair.

\begin{lemma}\label[lemma]{lem::pair}
Let $F$ and $D$ be as above. Suppose that $T_F(W) \ge B_n > 0$, where $\log B_n = n\sum_{i = 1}^k\lambda_i\log\lambda_i+o(n)$. For all sufficiently large $n$, there is a measurable labeling of $[0,1]$ by the classes of $F$ such that the singleton labels have total measure $o(1)$ and the following holds. For every $u\ne v$ and almost every $(x,y)$ with $t_{uv}(x,y) > B_n/n^3$, the labels of $x,y$ are $\sigma(h(u)),\sigma(h(v))$, respectively, for some $\sigma\in\Aut A$.
\end{lemma}

\begin{proof}
We consider two cases. In the first, no vertex is fixed. In the second, we fix $u,v$ at $x,y$ as in the statement and omit their mutual test. Choose one further vertex from each of the first $k$ classes. By averaging, we may fix their locations so that the probability of success is at least $B_n/(2n^3)$.

Let $W_1 \ce W$ and $W_0 \ce 1-W$. For $i\in[k]$, let $f_i(z)$ be the probability that a vertex in $V_i$ placed at $z$ passes all tests to the fixed vertices. Thus,
\[
 f_i(z) = \prod_{v\text{ fixed}}W_{D_{i,h(v)}}(z,x_v).
\]
The patterns on the $k$ representatives are distinct, so $\sum_i f_i \le 1$. Let $p_i \ce \int f_i$, let $\ell_i$ be the number of remaining vertices in $V_i$, and let $L \ce \sum_i\ell_i$. Keeping only the tests just described and applying the weighted AM--GM inequality, we have
\begin{equation}\label{eq::anchors}
 \frac{B_n}{2n^3} \le \prod_i p_i^{\ell_i}
 \le \prod_i(\ell_i/L)^{\ell_i}
 = \exp\bigg(n\sum_i\lambda_i\log\lambda_i+o(n)\bigg).
\end{equation}
Taking $n$th roots gives $p_i = \lambda_i+o(1)$, since the unique maximizer of $\prod_i p_i^{\lambda_i}$ on $\sum_i p_i \le 1$ is $(\lambda_1,\ldots,\lambda_k)$.

We claim that for all $i,j\in[k]$,
\begin{equation}\label{eq::matching}
 \int f_i(z)f_j(z')|W(z,z')-A_{ij}|\,dz\,dz' = o(1).
\end{equation}
Indeed, conditional on passing the tests to the fixed vertices, the remaining locations in the first $k$ classes are independent, with densities $f_i/p_i$. Choose $\Omega(n)$ disjoint pairs between $V_i$ and $V_j$, or within $V_i$ if $i = j$. If the integral in \cref{eq::matching} is at least $\eps > 0$, each pair fails with probability at least $\eps$. The tests on these pairs are independent. Hence, the middle product in \cref{eq::anchors} can be multiplied by $(1-\eps)^{\Omega(n)}$ while remaining an upper bound on the success probability, a contradiction.

Fix one family $g_1,\ldots,g_k$ obtained with no fixed pair. Give $x$ a label $h$ minimizing
\begin{equation}\label{eq::cost}
 C_g(x,h) \ce \sum_{j = 1}^k\int g_j(z)|W(x,z)-D_{hj}|\,dz,
\end{equation}
breaking ties by the order of the labels. The sum of any two distinct costs is bounded away from zero, since the two rows differ on some column $j$ with $\int g_j = \lambda_j+o(1)$. By \cref{eq::matching}, $\sum_i\int g_i(x)C_g(x,i)\,dx = o(1)$. Since $\sum_i\int g_i = 1-o(1)$, the singleton labels have total measure $o(1)$.

Now let $f$ be a family obtained with a fixed pair and let $R_{ij} \ce \int f_i g_j$. Its row and column sums are $\lambda_i+o(1)$ and $\lambda_j+o(1)$, respectively. By \cref{eq::matching} applied to both families and the triangle inequality,
\begin{equation}\label{eq::overlap}
 R_{ij} R_{bl}|A_{ib}-A_{jl}| = o(1)
 \qquad\text{for all }i,j,b,l\in[k].
\end{equation}
Indeed, insert $W(z,z')$ between the two entries and use $0 \le f_i,g_j \le 1$.

Every limit of these matrices is supported on an automorphism of $A$. To see this, suppose that row $i$ of a limit meets columns $j$ and $j'$. For every $l$ there is a positive entry in column $l$, say in row $b$. By \cref{eq::overlap}, $A_{jl} = A_{ib} = A_{j'l}$. Hence, $j = j'$. All row and column sums are positive, so the support is a permutation, which preserves $A$ by \cref{eq::overlap}. Since the set of permutations is finite, compactness now gives a $\sigma\in\Aut A$ with $\sum_i R_{i,\sigma(i)} = 1-o(1)$.

Finally, $f_i(z) \le W_{D_{h(u),i}}(x,z)$. Since $\sigma$ preserves $D$, we have
\[
 C_g(x,\sigma(h(u))) \le \sum_i\int g_{\sigma(i)}(z)(1-f_i(z))\,dz
 \le 1-\sum_i R_{i,\sigma(i)} = o(1).
\]
The same holds for $v$ and $y$ with the same $\sigma$. Thus, both labels are forced. All estimates are uniform over the admissible fixed pairs and choices of representatives, since otherwise the preceding argument applies to a sequence of exceptions.
\end{proof}

\subsection{Correcting the pairs}\label{subsec::correct}

Let $U$ agree with $D$ on the parts given by \cref{lem::pair}, keeping $W$ unchanged inside each singleton part. Let $\delta \ce \int |W-U|$ and let $P$ be the probability that every vertex of $F$ is assigned according to a common extended automorphism. We claim that
\begin{equation}\label{eq::coupling}
 T_F(W)-T_F(U) \le \delta\big(B_n/n-P\big).
\end{equation}
Use the same locations and the same uniform random numbers for the edge tests in both graphons. If $W$ succeeds and $U$ fails, some pair $uv$ fails a test in $U$ that it passes in $W$. This pair cannot lie inside a singleton part, where $U=W$. Thus $U$ prescribes the wrong adjacency for $uv$. By \cref{lem::pair}, $t_{uv}(x,y) \le B_n/n^3$ for almost all such locations. The omitted test is independent of the other tests given $x,y$, and its success probability is $|W(x,y)-U(x,y)|$ there. Integrating and summing over pairs gives at most $\delta B_n/n$.

Conversely, on each assignment counted by $P$, the graphon $U$ succeeds. Some prescribed pair of parts has average error at least $\delta$. Every such assignment tests this pair, also when the two parts coincide. Conditional on the assignment, the probability of failure in $W$ is therefore at least $\delta$. This proves \cref{eq::coupling}.

\begin{proof}[Proof of \cref{pro::reduction}]
Take $B_n \ce \prod_i(n_i/n)^{n_i}$, which is attained by the identity assignment at these proportions. For a maximizer $W$, \cref{lem::pair} applies. There are no singletons, so $T_F(U) = P$ by \cref{eq::orb}. By \cref{eq::coupling}, $P \ge (1-1/n)B_n > B_n/n$ for large $n$. Since $T_F(W) \ge T_F(U)$, we have $\delta = 0$.
\end{proof}

Restricting the count to injective samples gives a finite version.

\begin{proposition}\label[proposition]{pro::finitehost}
Under the assumptions of \cref{pro::reduction}, let $M = M(n)$ satisfy $M/n\to\infty$. Then, for all sufficiently large $n$, every $M$-vertex graph maximizing the number of induced copies of $F$ is a blow-up of $A$.
\end{proposition}

\begin{proof}
Choose $M_i$ by rounding $Mn_i/n$ so that $\sum_i M_i = M$. If we sample $n$ vertices independently with replacement from a blow-up with these class sizes, the probability of an injective identity assignment is
\[
 B_n \ce \frac{1}{M^n}\prod_i\prod_{j = 0}^{n_i-1}(M_i-j).
\]
Since $(M_i-j)/M = \lambda_i+o(1)$ uniformly, $B_n$ satisfies the hypothesis of \cref{lem::pair}.

Represent an extremal graph $G$ by its graphon with $M$ equal parts. Its labeled probability is at least the probability of an injective success, which is at least $B_n$. The labeling in \cref{eq::cost} is constant on each vertex part. Correct the distinct vertex pairs according to these labels to obtain a graph $G'$, and let $\delta \ce 2|E(G)\triangle E(G')|/M^2$.

Count only injective successes in both graphs, still sampling with replacement. The upper bound $\delta B_n/n$ for successes lost on passing from $G$ to $G'$ remains valid, since we may drop injectivity when bounding each omitted test. Every injective success in $G'$ follows an automorphism. Conditional on such a class assignment and injectivity, each tested pair is uniform among the distinct vertex pairs in the corresponding classes. Thus, the failure probability in $G$ is at least $\delta$ by the same averaging argument. If $P$ is the injective success probability in $G'$, we obtain $B_n \le (1-\delta)P+\delta B_n/n$. Hence, $P > B_n/n$, and extremality forces $\delta = 0$.
\end{proof}

\section{A graph with exactly two maximizing densities}\label{sec::two}

For $-1/3 < X < 1$, let $r(X) \ce (1+3X,1-X,1-X,1-X)/4$. We will need two choices of $m$. We treat them together.

\begin{proposition}\label[proposition]{pro::two}
Let $\alpha\in\{1,3/2\}$ and $m = 4d^2/3-d^\alpha$, where $d$ is a sufficiently large multiple of three and $m$ is an integer. Then, up to simultaneous permutations of the columns, the only extremal graphons for $F(d,m)$ are the blow-ups $W_-$ and $W_+$ of $B$ with respective weights
\[
 \tfrac12\big(r(X),r(Y)\big)
 \qquad\text{and}\qquad
 \tfrac12\big(r(Y),r(X)\big)
\]
for some $X,Y$ satisfying $X+Y \sim v^2/d^2$ and $X-Y \sim v/d$, where $v \sim 3d^{(\alpha-2)/2}/4$. In particular, writing $e_\pm \ce e(W_\pm)$, we have
\begin{equation}\label{eq::gap}
 \Delta \ce e_+-e_- = \frac{3}{16}(X^2-Y^2)
 \sim \frac{81}{1024}d^{3\alpha/2-6}.
\end{equation}
\end{proposition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \offset/\host/\topdev/\botdev in
  {0/{W_-}/.36/-.24,8.35/{W_+}/-.24/.36}{
 \begin{scope}[shift={(\offset,0)}]
  \node[ink] at (2.10,1.85) {$\host$};
  \foreach \i in {1,...,4}{
   \pgfmathsetmacro{\factorcol}{\i==1 ? 1 : -1/3}
   \foreach \row/\dev/\col/\letter in {1.02/\topdev/ink/a,0/\botdev/sea/b}{
    \pgfmathsetmacro{\htbar}{.67+\factorcol*\dev}
    \fill[\col] ({1.40*(\i-1)-.64},{\row-.5*\htbar}) rectangle ++(1.28,\htbar);
    \node[white,inner sep=0pt] at ({1.40*(\i-1)},\row) {$\letter_{\i}$};
   }
  }
 \end{scope}
}
\draw[coral,thick,{Stealth}-{Stealth}] (5.10,.51)--(7.45,.51)
 node[midway,above=2pt,font=\small]{exchange $x,y$};
\end{tikzpicture}
\caption{The two extremal blow-ups in \cref{pro::two}. The heights represent the class measures, with differences exaggerated. Exchanging the two rows of weights leaves the edges of $B$ fixed.}\label{fig::hosts}
\end{figure}

\subsection{The polynomial to be maximized}\label{subsec::polynomial}

By \cref{pro::reduction}, it suffices to consider blow-ups of $B$. Every automorphism of $B$ simultaneously permutes the four pairs. For given images $i,j$ of the first two columns there are two choices for the last two columns. For $B$ the argument for \cref{eq::orb} works for all nonempty classes, since any two vertices of $B$ are distinguished by a third. The labeled probability is $2P_d(x,y)$, where
\begin{equation}\label{eq::P}
 P_d(x,y) = \prod_{\ell = 1}^4(x_\ell y_\ell)^m
 \sum_{i\ne j} (x_i y_i)(x_j y_j)
    \left(\frac{x_i y_j}{y_i x_j}\right)^d.
\end{equation}
Here $x_i,y_i \ge 0$ and $\sum_i(x_i+y_i) = 1$. After cancellation all exponents are positive. Hence, $P_d$ vanishes on the boundary. Exchanging $x$ and $y$ interchanges the terms indexed by $(i,j)$ and $(j,i)$. The edge density is
\begin{equation}\label{eq::edge}
 e(x,y) = \left(\sum_i x_i\right)^2-\norm{x}^2+2\ip{x}{y}.
\end{equation}

At a maximizer, normalize the twelve summands of \cref{eq::P} to a probability distribution on ordered pairs $(i,j)$. Denote its first and second marginals by $p_i$ and $q_i$, respectively. Differentiating $\log P_d$ on the simplex gives
\begin{equation}\label{eq::stationarity}
 N x_i = m+p_i+q_i+d(p_i-q_i),\qquad
 N y_i = m+p_i+q_i-d(p_i-q_i).
\end{equation}
Indeed, the Lagrange multiplier is $N$ by homogeneity, and $Nx_i,Ny_i$ are the expected exponents. In particular, $\sum_i x_i = \sum_i y_i = 1/2$ and
\begin{equation}\label{eq::dotgap}
 e(y,x)-e(x,y) = \norm x^2-\norm y^2
 = \frac{4d}{N^2}\sum_i(p_i+q_i)(p_i-q_i),
\end{equation}
since $\sum_i(p_i-q_i) = 0$. These identities hold for every $m \ge d$, including the example in \cref{thm::finite}.

We first show that every maximum has one exceptional column. The choice $m\sim4d^2/3$ makes the quadratic term vanish in three directions in the limit. Using the symmetries of the four columns, we can maximize a strictly concave function of three squared coordinates.

\subsection{Locating the maxima}\label{subsec::maxima}

\begin{proof}[Proof of \cref{pro::two}]
Write $V = \{v\in\R^4:\sum_i v_i = 0\}$. On the positive region with both row sums $1/2$, use the bijective coordinates $u,t\in V$ given by
\[
 x_i = \frac{\exp((u_i+t_i)/(2d))}{2\sum_j\exp((u_j+t_j)/(2d))},
 \qquad
 y_i = \frac{\exp((u_i-t_i)/(2d))}{2\sum_j\exp((u_j-t_j)/(2d))}.
\]
By \cref{eq::stationarity}, each weight is $1/8+O(1/d)$. Centering the logarithms shows that $u,t$ at any maximizer are bounded independently of $d$.

Let $a \ce 1/d$, $h \ce N/2 = 4m+2$, and $K(v) \ce \log(\tfrac14\sum_i e^{v_i})$. Write $P_*$ for the value at the uniform weights. Since each row has total exponent $h$, the logarithm $L_a \ce \log(P_d/P_*)$ satisfies
\begin{align}
 L_a(u,t) = {}&\log\left(\frac1{12}\sum_{i\ne j}
                  e^{t_i-t_j+a(u_i+u_j)}\right)\nonumber\\
 &-h\left[K\left(\frac{a(u+t)}2\right)+
          K\left(\frac{a(u-t)}2\right)\right]. \label{eq::L}
\end{align}
Let $\gamma \ce 1/3-ha^2/16 = d^{\alpha-2}/4-a^2/8$. In \cref{eq::L}, write $h = 16(1/3-\gamma)/a^2$ and regard $a$ and $\gamma$ as independent parameters. Since $K(v) = \norm v^2/8+O(\norm v^3)$ on $V$, the resulting function $L_{a,\gamma}(u,t)$ extends analytically across $a = 0$. We write $L_a$ for $L_{a,\gamma}$ at the prescribed value of $\gamma$ and $L_0$ for $L_{0,0}$. Thus,
\begin{equation}\label{eq::L0}
 L_0(u,t) = \log\E e^{t_I-t_J}-\frac{\norm u^2+\norm t^2}{3},
\end{equation}
where $(I,J)$ is uniform on ordered distinct indices in $[4]$.

Let $Z = t_I-t_J$ and $R = \norm t^2$. The distribution of $Z$ is symmetric, $\E Z^2 = 2R/3$, and $Z^2 \le 2R$ by Cauchy--Schwarz. Thus, for every integer $b \ge 1$,
\[
 \E Z^{2b} \le (2R)^{b-1}\frac{2R}{3}
 \le (2b-1)!!\left(\frac{2R}{3}\right)^b.
\]
The second inequality uses $(2b-1)!! \ge 3^{b-1}$, strictly for $b \ge 3$. Summing the exponential series gives $\E e^Z \le e^{R/3}$, strictly if $R > 0$. Hence, $(0,0)$ is the unique global maximum of $L_0$ in \cref{eq::L0}. Convergence is uniform on compact sets. The boundedness proved above and $L_a(0,0) = 0$ imply that every maximizer tends to $(0,0)$ as $d\to\infty$.

The Hessian of $L_{0,0}$ in $u$ is $-2\,\Id/3$. By the analytic implicit function theorem, the equation $\nabla_u L_{a,\gamma} = 0$ has a unique solution $u = U(a,\gamma,t)$ near the origin, analytic in $(a,\gamma,t)$. Simultaneous permutation symmetry gives $U(a,\gamma,0) = 0$, and exchanging the two rows gives $U(a,\gamma,-t) = U(a,\gamma,t)$. In particular, $U(a,\gamma,t) = O(\norm t^2)$ uniformly. It remains to maximize $G_{a,\gamma}(t) \ce L_{a,\gamma}(U(a,\gamma,t),t)$ near the origin.

To exploit the permutations of the four columns, use the isometry $\R^3\to V$ given by
\begin{equation}\label{eq::iso}
 t = \tfrac12(z_1+z_2+z_3,\ z_1-z_2-z_3,\ -z_1+z_2-z_3,\ -z_1-z_2+z_3).
\end{equation}
Permuting $z_1,z_2,z_3$ or changing two of their signs merely permutes the four entries of $t$, since the sign triples in \cref{eq::iso} have product $+1$. Changing all three signs sends $t$ to $-t$. By uniqueness of $U$, the function $G_{a,\gamma}$ is invariant under all signed permutations of $z$. Its convergent power series has only even powers of each $z_i$, so
\[
 G_{a,\gamma}(t) = g(a,\gamma,s),\qquad s = (z_1^2,z_2^2,z_3^2),
\]
where $g$ is analytic near $(0,0,0)$ and symmetric in the three coordinates of $s$.

At $a = \gamma = 0$ we have $U(0,0,t) = 0$. The twelve differences $t_i-t_j$ are the four signed sums $\pm z_b\pm z_c$ for each $b < c$. Consequently
\[
 \E e^{t_I-t_J} = \tfrac13\sum_{1 \le b < c \le 3}\cosh z_b\cosh z_c.
\]
Writing $S \ce \sum_i s_i = \norm t^2$, the expansion of the last expression is $1+S/3+(3S^2-\sum_i s_i^2)/72+O(S^3)$. Hence,
\begin{equation}\label{eq::sq}
 g(0,0,s) = -\frac{S^2+\sum_i s_i^2}{72}+O(\norm s^3).
\end{equation}
The Hessian in $s$ at the origin is $-(\Id+\1\1^{\mathsf T})/36$. Thus, $g(a,\gamma,\cdot)$ is strictly concave on a fixed small cube $[0,\eta]^3$ whenever $|a|$ and $|\gamma|$ are sufficiently small. We now return to $a = 1/d$ and $\gamma = d^{\alpha-2}/4-a^2/8$. For sufficiently large $d$, every global maximizer lies in this cube, and every point in the cube is feasible by taking square roots and using $u = U(a,\gamma,t)$. By symmetry the unique maximizing triple has the form $(\rho,\rho,\rho)$.

Since $U(a,\gamma,t) = O(\norm t^2)$ and $\nabla_u L_{a,\gamma}(0,0) = 0$, the quadratic term in $t$ is unchanged by eliminating $u$. By \cref{eq::L}, it equals $\gamma S$. Hence, $\rho > 0$. By analyticity and \cref{eq::sq}, differentiating in any coordinate at the maximum gives $0 = \gamma-\rho/9+O((a+\gamma)\rho+\rho^2)$. Since $a = O(\gamma)$ and $\rho\to 0$, we obtain $\rho = 9\gamma+O(\gamma^2)$. The eight sign choices give precisely the permutations of
\begin{equation}\label{eq::tstar}
 t = (3v,-v,-v,-v)\quad\text{and its negative},\qquad
 v \ce \sqrt{\rho}/2 \sim 3d^{(\alpha-2)/2}/4.
\end{equation}

Consider the positive choice in \cref{eq::tstar}. By symmetry, the last three coordinates of $u$ agree and the weights are $\tfrac12(r(X),r(Y))$. The negative choice exchanges the rows. Let $A \ce p_1+q_1$ and $C \ce p_1-q_1$. Comparing the six ordered pairs containing $1$ with the other six in \cref{eq::L} gives
\[
 \frac{A}{1-A} = e^{a(u_1-u_2)}\cosh(4v),\qquad C = A\tanh(4v).
\]
Since $u_1-u_2 = O(v^2)$, we have $A-1/2\sim 2v^2$ and $C\sim 2v$. Subtracting \cref{eq::stationarity} at indices $1$ and $2$ gives
\[
 X+Y = \frac{16}{3N}(A-1/2)\sim v^2/d^2,\qquad
 X-Y = \frac{16d}{3N}C\sim v/d.
\]
Now \cref{eq::edge} gives \cref{eq::gap}. In particular, the two densities are distinct.
\end{proof}

We record two consequences. For $\alpha = 1$, we have $\Delta = (81/1024)d^{-9/2}+O(d^{-11/2})$, since $\rho = 9/(4d)+O(d^{-2})$ and the relative errors in the estimates for $A-1/2$ and $C$ are $O(d^{-1})$. Moreover, $e_- = 5/16-3X^2/16+3XY/8$, so both densities are $5/16-(81/1024+o(1))d^{-3}$.

For either choice of $\alpha$, for some constant $c > 0$ independent of $d$ and all $(u,t)$ near the origin, we have
\begin{equation}\label{eq::stable}
 \max L_a-L_a(u,t) \ge
 c\big(\norm{u-U(a,\gamma,t)}^2+\norm{s-\rho\1}^2\big).
\end{equation}
Indeed, integrate the negative Hessian bounds first from $u$ to $U(a,\gamma,t)$ and then from $s$ to $\rho\1$. We will use this estimate for weights whose copy density is close to the maximum.

\section{The set of maximizing densities}\label{sec::products}

\subsection{Finitely many maxima}\label{subsec::many}

The two constructions in \cref{fig::finite} use independent choices of $W_-$ and $W_+$ in equal parts, with complements in the two internal parts of the path.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,block/.style={circle,minimum size=4.5mm,inner sep=0pt,text=white}]
\begin{scope}
 \node[ink] at (2.85,1.95) {$J_{3,d}$};
 \foreach \j in {0,...,3}{
  \begin{scope}[shift={({1.90*\j},0)}]
   \draw[ink!70,line width=.85pt] (0,1.29)--(-.51,.46)--(.51,.46)--cycle;
   \foreach \i/\xx/\yy in {1/0/1.29,2/-.51/.46,3/.51/.46}{
     \ifnum\i>\j \node[block,fill=sea] at (\xx,\yy) {$-$};
     \else \node[block,fill=coral] at (\xx,\yy) {$+$};\fi}
   \node[ink] at (0,-.13) {$j=\j$};
  \end{scope}
 }
 \draw[ink!40] (-.42,-.56)--(6.12,-.56);
 \foreach \j in {0,...,3}{\fill[ink] ({1.90*\j},-.56) circle (2.35pt);}
 \draw[ink!80,{Stealth}-{Stealth}] (1.90,-1.00)--(3.80,-1.00)
  node[midway,fill=white,inner sep=1.3pt] {$\Delta/9$};
\end{scope}
\draw[light] (7.00,-1.20)--(7.00,2.08);
\begin{scope}[shift={(8.35,0)}]
 \node[ink] at (2.80,1.95) {$S_d$};
 \draw[ink!75,line width=1.2pt] (0,.90)--(5.60,.90);
 \foreach \x/\lab/\col in {0/{F_d}/sea,1.867/{\overline{F_d}}/ink,3.733/{\overline{F_d}}/ink,5.60/{F_d}/sea}{
  \node[draw=\col,fill=\col!6,minimum width=1.24cm,minimum height=.78cm,inner sep=1pt,rounded corners=2pt]
        at (\x,.90) {$\lab$};}
 \draw[ink!40] (-.42,-.56)--(6.02,-.56);
 \foreach \j in {0,...,4}{\fill[ink] ({1.4*\j},-.56) circle (2.35pt);}
 \node[ink] at (2.80,-.10) {$1/2$};
 \draw[ink!80,{Stealth}-{Stealth}] (2.80,-1.00)--(4.20,-1.00)
  node[midway,fill=white,inner sep=1.3pt] {$\Delta/16$};
\end{scope}
\end{tikzpicture}
\caption{The constructions in \cref{subsec::many}. A line joining two blocks represents all edges between them. On the left, $j$ counts the blocks using $W_+$ instead of $W_-$. On the right, the two internal blocks are complemented. The dots give the maximizing densities on separate scales.}\label{fig::finite}
\end{figure}

\begin{proof}[Proof of \cref{thm::main}~(1)]
Let $r \ce k-1$ and let $J_{r,d}$ be the join of $r$ copies of $F_d$. Apply \cref{pro::reduction} to the join of $r$ copies of $B$. The rows are distinct, since rows from different copies differ at a diagonal position. The complement of $B$ is connected, so an automorphism permutes the copies and acts within each copy by an automorphism of $B$.

Let $w_j$ be the mass of the $j$th copy and $(x^{(j)},y^{(j)})$ its eight weights normalized to sum to one. Summing over the possible images of the copies gives
\[
 T_{J_{r,d}} = r!\prod_{j = 1}^r \big[w_j^N\, 2P_d(x^{(j)},y^{(j)})\big].
\]
By AM--GM, $w_j = 1/r$ at a maximum, and the remaining factors can be maximized independently. By \cref{pro::two},
\[
 \GG(J_{r,d}) = \left\{1-\frac1r+\frac{(r-j)e_-+je_+}{r^2}\ \middle|\ j = 0,\ldots,r\right\}.
\]
These $k$ densities form an arithmetic progression with common difference $\Delta/r^2$.
\end{proof}

\begin{proof}[Proof of \cref{thm::main}~(3)]
Substitute $F_d$ at the endpoints of a path on four vertices and $\overline{F_d}$ at its internal vertices, making consecutive blocks completely adjacent. Call the resulting graph $S_d$. The permutation sending $(1,2,3,4)$ to $(3,1,4,2)$ maps the path to its complement and interchanges the two block types. Hence, $S_d$ is self-complementary.

Let $A_B$ denote the adjacency matrix of $B$. The two endpoint blocks have matrix $A_B$, and the two internal blocks have matrix $\1\1^{\mathsf T}-A_B$, including the diagonal. The resulting matrix has distinct rows. Within a block this follows from $B$, and rows in different blocks differ because the restriction to one's own block is nonconstant whereas an outside row is constant there. Every automorphism preserves the diagonal and thus preserves the union of the two endpoint blocks. The endpoint blocks are the connected components on that union. Each internal block is identified by the endpoint block it sees. Hence, the only block permutations are the identity and reversal, and the action within each block is by $\Aut B$.

By \cref{pro::reduction}, the same product formula holds with a factor $2$ for path reversal in place of $r!$ and four factors of $2P_d$, since complementing a block and its target preserves the labeled probability. Hence, the four masses are $1/4$, and
\begin{align*}
 \GG(S_d) & = \left\{\frac38+\frac{e_i+e_j+(1-e_k)+(1-e_l)}{16}\ \middle|\ i,j,k,l\in\{-,+\}\right\}\\
 & = \{1/2+j\Delta/16 \mid -2 \le j \le 2,\ j\in\mathbb Z\}.\qedhere
\end{align*}
\end{proof}

\subsection{An interval of global maxima}\label{subsec::plateau}

Let $H_d$ be obtained from $F_d$ by adding two nonadjacent vertices $c,f$. Join $c$ to all the $a$-classes and $f$ to all the $b$-classes, as in \cref{fig::tree}. The following observation explains why the parts corresponding to $c$ and $f$ allow a recursive construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i in {1,...,4}{
  \coordinate (a\i) at ({1.52*(\i-1)},1.25);
  \coordinate (b\i) at ({1.52*(\i-1)},0);
  \draw[ink,line width=.75pt] (a\i)--(b\i);
}
\draw[ink,line width=.8pt] (a1)--(a2)--(a3)--(a4);
\foreach \i/\j/\rise in {1/3/.60,2/4/.60,1/4/1.03}{
  \draw[ink,line width=.75pt] (a\i) .. controls +(0,\rise) and +(0,\rise) .. (a\j);
}
\coordinate (c) at (2.28,2.94);
\coordinate (f) at (2.28,-1.25);
\foreach \i in {1,...,4}{
  \draw[coral,line width=.85pt] (c)--(a\i) (f)--(b\i);
  \fill[ink] (a\i) circle (3.1pt) node[below right,inner sep=3pt] {$a_{\i}$};
  \fill[sea] (b\i) circle (3.1pt) node[above right,inner sep=3pt] {$b_{\i}$};
}
\fill[coral] (c) circle (3.5pt) node[right=4pt] {$c$};
\fill[coral] (f) circle (3.5pt) node[right=4pt] {$f$};
\draw[light] (5.93,-1.22)--(5.93,2.96);
\begin{scope}[shift={(9.54,.84)}]
 \draw[ink!70,line width=.8pt]
   (0,1.52)--node[above left,inner sep=1.5pt,ink] {$c$} (-1.5,0)
   (0,1.52)--node[above right,inner sep=1.5pt,ink] {$f$} (1.5,0);
 \foreach \x in {-1.5,1.5}{
   \draw[ink!70,line width=.8pt] (\x-.78,-1.52)--(\x,0)--(\x+.78,-1.52);
 }
 \foreach \x/\y/\sgn/\col in {0/1.52/-/sea,-1.5/0/+/coral,1.5/0/-/sea,
   -2.28/-1.52/-/sea,-.72/-1.52/+/coral,.72/-1.52/+/coral,2.28/-1.52/-/sea}{
    \node[circle,fill=\col,minimum size=.58cm,inner sep=0pt,text=white] at (\x,\y) {$\sgn$};}
 \foreach \i in {0,1,2}{
    \node[ink,anchor=west] at (2.94,{1.52*(1-\i)}) {$k_{\i}=\i$};}
\end{scope}
\end{tikzpicture}
\caption{The graph $H_d$ with each of its eight ordinary classes drawn as one vertex (left) and the first three levels of an extremal graphon (right). A sign specifies $W_-$ or $W_+$ on the ordinary part. The two children occupy the parts for $c$ and $f$, and $k_i$ counts the plus signs at depth $i$.}\label{fig::tree}
\end{figure}

A set of vertices is a \emph{module} if every outside vertex is either complete or anticomplete to it. Suppose a connected graph $D$ on at least three vertices has no proper module of size at least two. Replace its vertices by independent sets, some of which may be singletons. Every proper module of the resulting graph lies in one class. Indeed, the classes it meets form a module of $D$. If it meets every class, any omitted vertex has both a neighbor and a nonneighbor in the module.

In a blow-up of $D$ with arbitrary graphons inside the singleton parts, the preimage of every part in a successful sample is a module. Hence, either the whole sample lies inside one singleton part or each used part receives vertices of only one class. In the latter case counting forces an automorphism of $D$. We apply this observation only when the automorphisms preserve the singleton labels as a set.

\begin{proof}[Proof of \cref{thm::main}~(2)]
The graph $B$ has no proper module of size at least two. Two clique vertices force their private leaves into the module, two leaves force their neighbors, and a mixed pair forces at least two further clique vertices. A module with two clique vertices and their leaves then contains every remaining clique vertex, and hence all leaves. In the graph obtained by adding $c,f$ to $B$, meeting $B$ twice forces all of $B$ and then $c,f$. The remaining cases are impossible since the ten rows on $B$ differ pairwise in at least two coordinates.
The vertices $c,f$ have degree four in this graph, while $a_i,b_i$ have degrees five and two. Thus, every automorphism fixes $c$ and $f$, and every automorphism of $B$ extends.

Let $n \ce N+2$ and $T^* \ce \max_W T_{H_d}(W)$. Take a maximizing graphon $W$. Giving each singleton measure $1/n$ and dividing the remaining measure equally among the eight classes gives the lower bound $B_n \ce 8^{-N}(1-2/n)^N/n^2$. Apply \cref{lem::pair} with this $B_n$. Let $\alpha,\beta$ be the measures of the parts corresponding to $c,f$ in the corrected graphon $U$. Since $\alpha+\beta = o(1)$, the observation above and \cref{eq::coupling} give
\[
 B_n \le T^* \le (1-\delta)P+\delta B_n/n+\alpha^n+\beta^n,\qquad
 \alpha^n+\beta^n = o(B_n).
\]
Hence, $P \ge (1-o(1))B_n$. By \cref{eq::coupling} and optimality, $\delta = 0$.

Let $s \ce \alpha+\beta$ and $M \ce \max_W T_{F_d}(W)$. The three types of copies can be optimized independently. Thus, the normalized ordinary part is $W_-$ or $W_+$, and both singleton parts are themselves extremal for $H_d$. In particular,
\[
 T^* = (1-s)^N\alpha\beta M+(\alpha^n+\beta^n)T^*.
\]
Conversely, for any fixed $\alpha,\beta > 0$ with $s < 1/2$, repeating this choice recursively gives labeled density $(1-s)^N\alpha\beta M/(1-\alpha^n-\beta^n)$ by summing a geometric series. The unassigned measure after $j$ levels is $s^j$.

For fixed $s < 1/2$ the unique best split is equal. Indeed write $h = \alpha-s/2$. The numerator factor $\alpha\beta$ loses $h^2$, while the increase of $\alpha^n+\beta^n$ is at most $n(n-1)s^{n-2}h^2$ by Taylor's theorem. Cross multiplication proves strict loss for $h\ne0$ and large $n$. With an equal split the log quotient is strictly concave in $s\in(0,1/2)$, since the second derivative of $-\log(1-2(s/2)^n)$ is uniformly $o(1)$.
Consequently, there is a unique optimal $s$, and each child has relative measure $s/2$.

Let $q \ce (s/2)^2$, $b \ce (1-s)^2\Delta$, and $e_* \ce ((1-s)^2e_-+s(1-s))/(1-2q)$. The all-minus choice has density $e_*$. Changing the choice at a node of depth $i$ from $W_-$ to $W_+$ adds $bq^i$ to the density, since the two row sums remain $1/2$. Let $k_i$ count the nodes at depth $i$ that use $W_+$. For example, \cref{fig::tree} has $(k_0,k_1,k_2)=(0,1,2)$. The equality conditions apply at every node, so
\begin{equation}\label{eq::digits}
 \GG(H_d) = e_*+b\left\{\sum_{i \ge 0}q^ik_i\ \middle|\ k_i\in\{0,\ldots,2^i\}\right\}.
\end{equation}

Let $i_0$ be the first index for which $\sum_{j > i}(2q)^j \ge q^i$. It exists since the ratio of the two sides doubles at each step (see \cref{fig::spans}). For $i \ge i_0$, the intervals
\[
 kq^i+\left[0,\sum_{j > i}(2q)^j\right],\qquad k = 0,\ldots,2^i,
\]
cover $[0,\sum_{j \ge i}(2q)^j]$. Choosing the digits successively gives every point in the latter interval, since the remainders tend to zero. Distinct prefixes before $i_0$ give disjoint intervals since the first differing step exceeds all later changes. Thus, \cref{eq::digits} consists of exactly $\prod_{i < i_0}(2^i+1)$ intervals of length $b(2q)^{i_0}/(1-2q)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \offset/\spanlen/\stage in {.56/1.32/{i=i_0-1},7.85/2.64/{i=i_0}}{
 \begin{scope}[shift={(\offset,0)}]
  \node[ink] at ({1.85+.5*\spanlen},1.64) {$\stage$};
  \foreach \i/\col/\y in {0/sea/1.03,1/coral/.75,2/sea/1.03}{
   \draw[ink!20,densely dashed] (1.85*\i,.05)--(1.85*\i,1.23);
   \draw[\col,line width=2.2pt] (1.85*\i,\y)--++(\spanlen,0);
   \fill[\col] (1.85*\i,\y) circle (2.25pt);
   \draw[\col,line width=.85pt] ({1.85*\i+\spanlen},\y-.09)--++(0,.18);
  }
  \draw[ink!85,{Stealth}-{Stealth}] (0,.21)--(1.85,.21)
    node[midway,fill=white,inner sep=1.5pt] {$q^i$};
 \end{scope}
}
\draw[light] (7.03,-.04)--(7.03,1.81);
\end{tikzpicture}
\caption{Three consecutive choices of $k_i$ in \cref{eq::digits}, with the earlier digits fixed. Each segment runs from the smallest to the largest sum attainable with that choice. The ratio of its length $\sum_{j>i}(2q)^j$ to the spacing $q^i$ doubles at each step. At $i_0$ the segments first meet or overlap. The two panels use different scales.}\label{fig::spans}
\end{figure}

\section{The profile near the two maxima}\label{sec::fixed}

We next prove the first assertion of \cref{thm::local}. We first show that the same reduction works when the edge density is prescribed and the induced density is a fixed positive fraction of the maximum.

\begin{proposition}\label[proposition]{pro::fixed}
For every $c > 0$, all sufficiently large $d$, and every $e$ with $I_{F_d}(e) \ge c\,\ind(F_d)$, every extremal graphon at $e$ is a blow-up of $B$. In particular,
\begin{equation}\label{eq::constrained}
 I_{F_d}(e) = \frac{2N!}{|\Aut F_d|}
  \max_{\substack{x,y \ge 0,\ \sum_i(x_i+y_i) = 1\\e(x,y) = e}}P_d(x,y).
\end{equation}
\end{proposition}

Write the weights as $x = p r$ and $y = (1-p)l$ for probability vectors $r,l$. Keeping $r,l$ fixed, write $E(p)$ and $T(p)$ for the edge density and labeled probability, respectively. By \cref{eq::edge,eq::P},
\begin{equation}\label{eq::price}
 E(p) = p^2(1-\norm r^2)+2p(1-p)\ip r l,\qquad
 T(p) = T(1/2)[4p(1-p)]^{N/2}.
\end{equation}

\begin{proof}
Let $T^* \ce \max_W T_{F_d}(W)$ and let $W$ be extremal at $e$. Write $T_W \ce T_{F_d}(W)$, and define $T_U$ similarly. Apply \cref{lem::pair} with $B_N = cT^*$. Its hypothesis follows from \cref{eq::orb} by AM--GM. We strengthen the loss estimate in \cref{subsec::correct}. In every automorphism assignment there are at least $N/20$ disjoint pairs in a pair of parts of average error at least $\delta$, even if the parts coincide. The tests are independent given the assignment. Hence,
\[
 T_W(1-\delta/N) \le T_U e^{-N\delta/20},
 \qquad T_U \ge T_W e^{N\delta/25}.
\]
In particular, $\delta = O(1/N)$.

Every weight of $U$ is $1/8+O(1/d)$. Indeed, one of its 24 monomials has value at least $c8^{-N}/24$, and the maximum of that monomial is $8^{-N}\exp(O(1))$ by Taylor expansion. The log ratio to its maximum is minus $N$ times the relative entropy of its exponent proportions with respect to the weights. We use Pinsker's inequality $\sum_i a_i\log(a_i/b_i) \ge \norm{a-b}_1^2/2$ for probability vectors $a,b$. Indeed, the log-sum inequality applied to the indices with $a_i \ge b_i$ and to their complement reduces this to two coordinates. The second derivative in $a_1$ is then $1/a_1+1/(1-a_1) \ge 4$, and the minimum is at $a_1 = b_1$. This proves the weight estimate.
By \cref{eq::price}, $p = 1/2+O(1/d)$, $E'(p) = 3/4+O(1/d)$, and $E(1/2) = 5/16+O(d^{-2})$. Since $|e(U)-e| \le \delta$, changing $p$ by $O(\delta)$ restores $e$. The derivative of $\log T(p)$ is $O(\sqrt N)$ throughout this change. If $\delta > 0$, the cost $O(\sqrt N\,\delta)$ is smaller than the gain $N\delta/25$, contradicting optimality. Thus, $W = U$ almost everywhere.
\end{proof}

Let $J(e) \ce I_{F_d}(e)/\ind(F_d)$. For bounded $x$ and $e = 5/16+x\sqrt{9/(32N)}$, starting at either maximum and adjusting $p$ gives $p-1/2 = x/\sqrt{2N}+O(1/N)$. By \cref{eq::price} this gives a positive constant fraction of the optimum, so \cref{pro::fixed} applies. The same estimate for $p$ holds at the constrained maximum by the weight estimate in the proof. Since $T(1/2) \le T^*$ for every choice of the rows, we obtain
\[
 J\left(\tfrac5{16}+x\sqrt{\tfrac9{32N}}\right)\longrightarrow \exp(-x^2)
\]
uniformly on bounded intervals. To distinguish the two maxima, we need a much smaller scale. The two limits are shown in \cref{fig::scales}.

\begin{proposition}\label[proposition]{pro::branches}
Let $e = e_-+\theta\Delta$ with $\theta$ in a fixed compact interval containing $[0,1]$. For all sufficiently large $d$, every maximizing pair of weights in \cref{eq::constrained} has the form $p\,r(X),(1-p)r(Y)$ up to a simultaneous permutation. The profile is the maximum of two analytic functions which cross exactly once on $[e_-,e_+]$, at a strict local minimum. Moreover, uniformly on the given interval,
\[
 \frac{J(e_-+\theta\Delta)-1}{32N\Delta^2/9}
 \longrightarrow -\min\{\theta^2,(1-\theta)^2\}.
\]
\end{proposition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=1.21cm,y=2.67cm]
  \node[ink] at (0,1.23) {$\exp(-x^2)$};
  \foreach \y/\lab in {0/0,.5/{1/2},1/1}{
   \draw[light] (-2.5,\y)--(2.5,\y) node[pos=0,left,ink] {$\lab$};}
  \draw[light,dashed] (0,0)--(0,1);
  \draw[sea,line width=1.35pt] plot[domain=-2.5:2.5,samples=181] (\x,{exp(-\x*\x)});
  \foreach \x in {-2,-1,0,1,2}{\node[below,ink] at (\x,0) {$\x$};}
  \node[ink] at (0,-.31) {$x$};
 \end{scope}
 \begin{scope}[shift={(6.45cm,0cm)},x=3.18cm,y=10.68cm]
  \node[ink] at (.5,.3075) {$-\min\{\theta^2,(1-\theta)^2\}$};
  \foreach \y/\lab in {.25/0,.125/{-1/8},0/{-1/4}}{
   \draw[light] (-.45,\y)--(1.45,\y) node[pos=0,left,ink] {$\lab$};}
  \foreach \x/\lab in {0/0,.5/{1/2},1/1}{
   \draw[light,dashed] (\x,0)--(\x,.25);
   \node[below,ink] at (\x,0) {$\lab$};}
  \draw[sea,line width=1.35pt] plot[domain=-.45:.5,samples=101] (\x,{.25-\x*\x});
  \draw[coral,line width=1.35pt] plot[domain=.5:1.45,samples=101] (\x,{.25-(1-\x)*(1-\x)});
  \fill[sea] (0,.25) circle (2.25pt);
  \fill[coral] (1,.25) circle (2.25pt);
  \fill[ink] (.5,0) circle (2pt);
  \node[ink] at (.5,-.0775) {$\theta$};
 \end{scope}
\end{tikzpicture}
\caption{The two limiting profiles. On the left, $J(e)$ has a single peak in the limit on the scale $N^{-1/2}$. On the right, plotting $(J(e)-1)/(32N\Delta^2/9)$ on the scale $\Delta$ separates the peaks at $\theta=0$ and $\theta=1$.}\label{fig::scales}
\end{figure}

\begin{proof}
Use the coordinates $(u,t)$ from \cref{subsec::maxima} for the two normalized rows at equal masses. By \cref{eq::price}, the logarithm of the labeled probability, up to an additive constant, is
\[
 L_a(u,t)+H_0(p),\qquad H_0(p) \ce \frac N2\log(4p(1-p)).
\]
Starting at either maximum and moving $p$ costs $O(N\Delta^2) = O(a^7)$ in this expression. Hence, \cref{pro::fixed} applies. For any weights with at most this loss, $H_0(p)\le -2N(p-1/2)^2$ gives $|p-1/2|=O(\Delta)$. The monomial estimate in the proof of \cref{pro::fixed} bounds $(u,t)$. The strict limiting maximum forces $(u,t)\to 0$. By \cref{eq::stable}, $\norm{s-\rho\1}+\norm{u-U(a,\gamma,t)} = O(a^{7/2})$. Matching signs and using $\sqrt\rho = \Theta(\sqrt a)$ puts $(u,t)$ within $O(a^3)$ of one of the eight maxima.

Take a closed ball of radius $a^2$ about each such maximum in $(u,t)$, and restrict $p$ to $|p-1/2| \le a^2$. The trial at the center and the preceding localization put every constrained maximizer in the interior of its own set, since distinct centers are separated by $\Omega(\sqrt a)$. Throughout each ball, $\nabla^2 L_a \preceq -c_1a\Id$ for some fixed $c_1 > 0$. Indeed, at the center this follows from \cref{eq::stable}, since the derivative of the square map has singular values $2\sqrt\rho$ and the derivative of $U$ is bounded. The third derivatives of $L_a$ are uniformly bounded, so decreasing $c_1$ gives the claim on the whole ball.

At a constrained maximizer let $\mu \ce H_0'(p)/E_p$, where $E_p$ denotes the partial derivative in $p$. We have $E_p = 3/4+o(1)$ and $|\mu| = O(N\Delta) = O(a^{5/2})$. Since $H_0'' \le -4N$ and the second derivatives of $E$ are bounded, the function
\begin{equation}\label{eq::lagrange}
 \Phi_\mu \ce L_a+H_0-\mu E
\end{equation}
is strictly concave with negative definite Hessian on the entire product of the ball and the interval. The constrained maximizer is a stationary point of $\Phi_\mu$, so it is unique. Moreover, comparison with its value at the maximizer for another density gives a strict supporting line of slope $\mu$ for the log probability on this branch. The bordered Hessian is nonsingular since $E_p\ne 0$ and the Hessian of $\Phi_\mu$ is negative definite. The implicit function theorem now gives an analytic branch. Permutations of the three nondistinguished columns preserve the ball, so these columns agree by uniqueness. This leaves just two branches up to permutations, one for each row order.

Each log branch is strictly concave by its supporting lines. One is maximized at $e_-$ and the other at $e_+$. Hence, they cross exactly once between these densities with opposite slopes. This proves the first assertion of \cref{thm::local}.

For the limit, the normalized rows differ from uniform by $O(a^{3/2})$, and their derivatives in $(u,t)$ are $O(a)$. The dependence of $E(1/2)$ on these deviations is quadratic by \cref{eq::price}. Consequently, moving $O(a^3)$ from the center changes $E(1/2)$ by $O(a^{11/2}) = o(\Delta)$. On the branch with peak at $e_i$, $i\in\{-,+\}$, we obtain
\[
 p-1/2 = \tfrac43(e-e_i)+o(\Delta),\qquad
 \mu = -\tfrac{64}9N(e-e_i)+o(N\Delta).
\]
Integrating the log derivative $\mu$ from each peak and taking the larger value gives the asserted limit.
\end{proof}

For either branch, the required row mass is the solution near $1/2$ of
\begin{equation}\label{eq::XYprice}
 e = \tfrac34(1-X^2)p^2+\tfrac12(1+3XY)p(1-p).
\end{equation}
Thus, only two variables remain in the maximization.

\section{An interval of nonglobal local maxima}\label{sec::lower}

To prove the second assertion of \cref{thm::local}, we take two copies of $B$ with different class sizes. Interchanging the copies contributes an exponentially small term which favors one of the two maxima. A third component retains the exact row symmetry and gives an interval of edge densities.

\begin{proof}[Proof of the second assertion of \cref{thm::local}]
Let $d$ tend to infinity through squares of multiples of three and let $m \ce 4d^2/3-d^{3/2}$. Start with three disjoint graphs.
\begin{enumerate}[(1)]
\item Take $F(d,m)$ of order $N_1 \ce 8m+4$.
\item Replace every $a_i$ of $B$ by $2m$ vertices and every $b_i$ by $3m$ vertices. This graph has order $N_2 \ce 20m$.
\item Take the blow-up of $\overline B$ with the class sizes of $F_d$, of order $N_3 \ce 8(4d^2/3-d)+4$.
\end{enumerate}
All classes are independent, including those in the third graph. Add nonadjacent vertices $c,f$ with $c$ seeing all the $a$-classes and $f$ seeing all the $b$-classes of all three graphs. Denote the resulting connected graph by $H$ and let $n \ce N_1+N_2+N_3+2$.

Let $Q_1,Q_2,Q_3$ be the three polynomials in \cref{eq::orb}. The first and third are the polynomials of \cref{pro::two} for $\alpha = 3/2$ and $1$, respectively, since $\Aut \overline B = \Aut B$. Their two maximizing edge densities have gaps $\Delta_1 = \Theta(d^{-15/4})$ and $\Delta_3 = \Theta(d^{-9/2})$. Indeed, on $\overline B$ the edge density for weights $w$ of sum one is $1-\norm w^2-e_B(w)$, so exchanging rows reverses the change in edge density.

The second polynomial is $Q_2(x,y) = 24\prod_i x_i^{2m}y_i^{3m}$. Consider the lower-density maximizer $\tfrac12(r(X),r(Y))$ of the first graph. Let $\ell(t) \ce \log(1+3t)+3\log(1-t)$. By \cref{pro::two},
\begin{equation}\label{eq::tilt}
 \log\frac{Q_2(x,y)}{Q_2(y,x)}
 = -m\big(\ell(X)-\ell(Y)\big)\sim 4mv^3/d^3 > 0.
\end{equation}
Indeed, $\ell(t) = -6t^2+8t^3+O(t^4)$, $X+Y\sim v^2/d^2$, and $X\sim-Y\sim v/(2d)$. The quadratic and cubic terms in the difference are asymptotic to $-6v^3/d^3$ and $2v^3/d^3$, respectively. The sign persists under exponentially small changes of the weights since the derivatives of the log ratio are $O(m)$ near these weights.

The graph on the $26$ labels has no proper module of size at least two. A module meeting a component twice contains the whole component by the proof in \cref{subsec::plateau}, since complementation preserves modules. This forces both singletons and then all other vertices. For two ordinary vertices in different components, a neighbor of one in its own component distinguishes them. If at most one ordinary vertex is in the module, the rows on the ordinary vertices differ in at least two places, which again gives an outside vertex distinguishing a pair. The two singletons have degree $12$ and have different multisets of neighbor degrees. The two copies of $B$ may be exchanged, while $\overline B$ is fixed. Every ordinary automorphism extends by fixing $c,f$.

Write $u,v,w$ for the three vectors of actual class measures and $\alpha,\beta$ for the two singleton measures. By the module observation in \cref{subsec::plateau}, the contribution from copies meeting more than one part of a corrected graphon is
\[
 P = P_0+P_1,\qquad
 P_0 = \alpha\beta Q_1(u)Q_2(v)Q_3(w),\qquad
 P_1 = \alpha\beta Q_1(v)Q_2(u)Q_3(w).
\]
Let $M_0 \ce \max P_0$. By AM--GM, the five block measures maximizing $P_0$ are $(N_1,N_2,N_3,1,1)/n$, and the normalized weights in each component maximize its own polynomial. For $Q_2$ these are the exponent proportions.

Let $E_- < E_+$ be the two densities of these maximizers obtained by varying the first component, fixing an optimal choice in the third component, and leaving the singleton interiors empty. Define
\[
 g \ce E_+-E_- = (N_1/n)^2\Delta_1,\qquad
 \mathcal I \ce [E_+-g/4,E_++g/4].
\]
Changing the third choice and both singleton interiors alters the density by at most $\Delta_3+2/n^2 = o(g)$.

\begin{claim}\label[claim]{cla::window}
Every graphon maximizing $T_H$ either without restriction or subject to $e(W)\in\mathcal I$ admits a partition into the $26$ parts described above, with all adjacencies prescribed except within the two singleton parts. The graphon inside each singleton part is an unrestricted maximizer of $T_H$.
\end{claim}

\begin{proof}[Proof of \cref{cla::window}]
In both cases $T_H(W) \ge M_0$ by the trials above. Apply \cref{lem::pair} with $B_n = M_0$. The required exponential rate follows from AM--GM, since there are only a bounded number of monomials. With $P$ computed on the corrected graphon $U$, \cref{eq::coupling} gives
\begin{equation}\label{eq::tiny}
 M_0 \le T_H(W) \le (1-\delta)P+\delta M_0/n+\alpha^n+\beta^n.
\end{equation}
The last two terms $\alpha^n+\beta^n$ in \cref{eq::tiny} are $o(M_0 e^{-Cn})$ for each fixed $C > 0$. By relabeling the two $B$ components, we may assume $P_0 \ge P_1$. Thus, $P_0 \ge M_0/3$ for large $n$. The five block masses are within $O(n^{-1/2})$ of their optimal proportions by relative entropy, because the normalized shape factors are bounded above by their own maxima. The first two limiting masses are different. Interchanging them in the block-mass product incurs a positive limiting relative entropy, so $P_1 \le M_0 e^{-cn}$ for some fixed $c > 0$. Rearranging \cref{eq::tiny} gives
\[
 (1-\delta)(1-P_0/M_0)+(1-1/n)\delta
 \le (P_1+\alpha^n+\beta^n)/M_0 = O(e^{-cn}).
\]
Thus $\delta=O(e^{-cn})$ and $P_0/M_0=1-O(e^{-cn})$.

For completeness, if $p_i$ are the optimal block measures and $q_i$ are the actual ones, the ratio of the block factors is $\exp(-n\sum_i p_i\log(p_i/q_i))$. The ratio of each normalized factor to its maximum is at most one. Hence, all these ratios are $1-O(e^{-cn})$. By Pinsker's inequality the block measures and the second normalized vector are exponentially close to their maximizers. For components one and three, \cref{eq::price} first gives exponentially small deviations of the row sums from $1/2$. The monomial estimate in \cref{sec::fixed} bounds the centered logarithmic coordinates, and the strict limiting maximum forces them to tend to zero. By \cref{eq::stable}, the normalized vectors are exponentially close to optimal ones, decreasing $c$ if necessary.

Consequently, $e(W)$ and $e(U)$ are within $o(g)$ of the same one of $E_-,E_+$. In the constrained case they are both near $E_+$, so $U$ is admissible. Since $P > M_0/n$, \cref{eq::coupling} forces $\delta = 0$. Replacing the singleton interiors changes the density by at most $\alpha^2+\beta^2 = o(g)$ and preserves admissibility. Each interior must therefore be an unrestricted maximizer.
\end{proof}

At a constrained maximizer, exchange the rows in $u$. This preserves $P_0$ and both interior contributions. Since the first component is exponentially close to the higher-density choice, $P_1$ strictly increases by \cref{eq::tilt} and homogeneity. Thus, the constrained value is strictly smaller than the unrestricted one.

It remains to obtain an interval at the constrained value. Fix the top classes of any unrestricted maximizer. The normalized third component maximizes $Q_3$ since it is a common factor of both summands. Its row exchange preserves both summands and the cross-edge contributions, and changes the edge density by some $b > 0$ in absolute value. Repeat these same top classes independently inside both singleton parts at each level, allowing either order in the third component. The geometric series argument in \cref{subsec::plateau} gives the unrestricted maximum for every such choice.

Vary the choices only at nodes reached by concatenating the words $cf$ and $fc$. At each such node start with the lower-density order of the third component. Each word multiplies the contribution to edge density by $q \ce (\alpha\beta)^2$, even when $\alpha\ne\beta$. At depth $2j$ we therefore have $2^j$ independent changes of size $bq^j$. Since $0 < 2q < 1$, the argument following \cref{eq::digits} gives a nondegenerate interval. Place these unrestricted maximizers inside just one singleton part of a constrained maximizer. The resulting densities fill a nondegenerate interval in the interior of $\mathcal I$, with constant height equal to the constrained maximum. Every point of this interval is a local maximum.
\end{proof}

\section{Concluding remarks}\label{sec::remarks}

It would be interesting to determine the minimum order of a graph with at least two maximizing edge densities. By \cref{thm::finite} this order is at most $380$. In particular, we do not know whether $F(3,9)$ on $76$ vertices has this property.

For $B$ itself, the simple host with all four $a$-parts of mass $p/4$ and all four $b$-parts of mass $(1-p)/4$ allows arbitrary edges within the eight parts. Transversal copies alone give $8![p(1-p)/16]^4$ at every $e$ from $p^2/4+p/2$ to $3p^2/4+1/4$. The resulting bound is flat on $[5/16,7/16]$. Iterating the balanced host at $e = 5/14$ gives at least $(8!/8^8)/(1-8^{-7})$, strictly higher. Thus, the flat lower bound does not prove a plateau for $B$. The profile of $B$ itself remains open here.

The examples in \cref{subsec::many} contain an induced $P_4$. It remains to determine whether for every integer $k \ge 2$ some complete multipartite graph has at least $k$ local maxima, as conjectured by Balogh, Lidick\'y, and Luo~\cite[Conjecture 8]{BLL}.

\section{AI Declaration}

The proofs of multiple local maxima as well as the interval of maxima were found by ChatGPT Astra 6.3. It also created the initial write-up.

\appendix
\section{The graph on 380 vertices}\label[appendix]{sec::finite}

Let $F \ce F(6,47)$ and $N = 380$. Here $|\Aut F| = 2(54!\,42!)^2(47!)^4$, since the only nonidentity permutation of the classes preserving their sizes exchanges columns three and four. We first prove that $|\GG(F)| \ge 2$. The estimates in this appendix involve only elementary inequalities. We give the integer comparisons explicitly so that they can also be checked by the accompanying file \texttt{check\_peaks.py}.

\subsection{An explicit reduction}\label{subsec::finitepair}

\begin{lemma}\label[lemma]{lem::corrected}
Suppose that $T \ce T_F(W) \ge 24\cdot8^{-N}$. Then, there is a blow-up $U$ of $B$ such that, writing $\delta \ce \int|W-U|$, we have
\[
 T_F(U) \ge (1+.097\delta)T.
\]
\end{lemma}

\begin{proof}
We first prove the labeling assertion of \cref{lem::pair} with threshold $T/1900$. Work with $j = 0$ or $2$ fixed vertices as in that proof. For $j = 2$, assume that the probability with their mutual test omitted exceeds this threshold. Choose one further vertex in each of $a_1,a_3,a_4$. These three representatives suffice. The four clique labels give the binary triples of weights two and three, and the leaves give the other four triples. Thus, the functions $f_i$ defined in \cref{subsec::pair} still satisfy $\sum_i f_i \le 1$.

Write $D\ce 8^{380}\cdot1900^{j/2}$. Fix the three representatives by averaging so the remaining success probability is at least $24/D$. The remaining counts $\ell$ are $(53,42,46,46,42,54,47,47)$ less $j$ unit vectors. Let $L = 377-j$ and $A(v) = \prod_i v_i^{v_i}$.
For exponents $v$ of sum $l$, the maximum of the corresponding monomial on weights of sum at most $p$ is $A(v)(p/l)^l$. We use this bound three times, with $(\tau,u) = (.031,.014)$ for $j = 0$ and $(\tau,u) = (.062,.046)$ for $j = 2$.

Let $f'_i(z) \ce f_i(z)\1_{\{C_f(z,i) \le \tau\}}$, with $C_f$ defined as in \cref{eq::cost}. If a remaining vertex from class $i$ is placed at $z$ with $C_f(z,i) > \tau$, the masses available to the other vertices after testing against $z$ have sum at most $1-C_f(z,i) < 1-\tau$. Since $\sum_i \ell_i \int f_i \le 54$, summing over the possible vertices bounds the lost probability by
\[
 54\max_i A(\ell-\mathbf e_i)\left(\frac{1-\tau}{L-1}\right)^{L-1} < 12/D .
\]
Thus, the trimmed masses $v_i = \int f'_i$ satisfy $\prod v_i^{\ell_i} \ge 12/D$. Their unused mass is below $u$, since $A(\ell)((1-u)/L)^L < 12/D$.

Finally partition the labels into two groups. If one has count $k$ and mass $p$, allocating unused mass to either group, we have
\[
 \frac{12}{D} \le A(\ell)\left(\frac{p}{k}\right)^k
                     \left(\frac{1-p}{L-k}\right)^{L-k}.
\]
For fixed $\ell$, the right side decreases as $p$ moves away from $k/L$. At a lower cutoff $p < k/L$ it decreases in $k$ as well, since the log derivative is $\log(p(L-k)/(k(1-p)))$. The upper-cutoff case is reversed. Substituting the extreme counts in parentheses below gives the stated bounds. All three comparisons can be made by clearing denominators for the original vector $\ell$ and the $64$ choices of the two subtracted unit vectors. Write $g$ for the family $f'$ obtained with $j = 0$.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Mass tested & reference $g$ ($j = 0$)& rooted $f'$ ($j = 2$)\\
\midrule
Any single label & $ > .065$ (42) & $ > .035$ (40)\\
Two clique labels & $ > .164$ (88) & ---\\
Any four labels & $ > .35$ (176) & ---\\
Neighbors of a clique label & $ > .38$ (176) & $ > .31$ (174)\\
Neighbor of a leaf plus unused mass & $ < .21$ (53) & $ < .27$ (53)\\
\bottomrule
\end{tabular}
\end{center}

Form $R_{ij} = \int f'_i g_j$ as in \cref{subsec::pair}. Label the points by minimizing $C_g$ with ties broken as before. The row and column sums of $R$ are positive, since each family's smallest mass exceeds the other's unused mass. A point of $f'_i$ has degree greater than $.31-.062 = .248$ if $i$ is a clique label. A point of a reference leaf has degree below $.21+.031 = .241$. Conversely, a reference clique point has degree above $.38-.031 = .349$, whereas a rooted leaf point has degree below $.27+.062 = .332$. Thus, the overlap preserves the two types.
If $R_{ij} > 0$, choose a point where $f'_i$ and $g_j$ are both positive. The triangle inequality in \cref{eq::cost} at this point gives
\begin{equation}\label{eq::compare}
 \sum_{b,l} R_{bl}|A_{ib}-A_{jl}| \le .031+.062 = .093,
\end{equation}
where $A$ denotes the adjacency matrix of $B$. Indeed, each family has pointwise sum at most one, and restricting the functions only decreases the costs. Two different reference clique rows differ on four labels. Their weighted distance, with weights the column sums of $R$, exceeds $.35-.046 > 2\cdot.093$. Hence, one rooted clique row cannot meet two reference columns. Positive column sums give a permutation of the four clique labels.

A leaf must follow its clique neighbor under this permutation. Otherwise two reference clique columns already contribute more than $.164-.046 > .093$ to \cref{eq::compare}. Thus, the overlap is supported on an automorphism $\sigma$. For each fixed vertex the cost of its prescribed image under this automorphism is at most $1-\sum_i\int f'_i < .046$. Indeed, wherever $g_j > 0$, only $f'_{\sigma^{-1}(j)}$ can be positive, up to null sets. Use the final cost estimate in \cref{lem::pair} with this observation. The sum of costs at two distinct labels exceeds $2\cdot.065$, since the corresponding rows differ in at least two entries. This proves the common labeling assertion for the threshold $T/(5N)$.

Call a pair discrepant if its host labels prescribe the wrong adjacency. Mark its two endpoints, and repeat for every discrepancy. If there is a discrepancy, at least 84 vertices are marked.

Indeed, suppose two positions from different source classes share a host label. Their source rows differ on at least two classes. Every vertex in either class is marked, since its two adjacencies cannot both be correct. This includes the compared positions themselves if they lie in a distinguishing class, because both matrices have zero diagonal.

If no two source classes share a label, counting forces a bijection. Any discrepancy then marks both of the corresponding classes in full. Either way two entire classes are marked. Each has at least 42 vertices, and each pair marks at most two.

Let $U$ be the corrected host and $\delta = \int|W-U|$. On every discrepant pair, the conditional probability with its test omitted is at most $T/(5N)$. Integrating against the error of that cell, summing and dividing by $42$ bounds the probability of a successful incorrect assignment by $\binom N2\delta T/(42\cdot5N)$. Correct assignments lose at least $\delta T_{F(6,47)}(U)$ as in \cref{subsec::correct}. We conclude
\[
 T \le (1-\delta)T_{F(6,47)}(U)+\frac{N-1}{420}\delta T .
\]
Since $1-379/420 > .097$, rearranging gives the result.
\end{proof}

\subsection{Weights close to the maximum}\label{subsec::finiteopt}

By \cref{lem::corrected}, every unrestricted maximizer is a blow-up of $B$. Use \cref{eq::L} with $a = 1/6$, $h = 190$ and $\gamma = 1/3-ha^2/16 = 1/288$. Use the isometry \cref{eq::iso} for both $t$ and $u$, writing $t = Hz$, $u = Hw$. Let $s_i = z_i^2$, $R = \sum s_i$. For the constrained problem later, we consider all normalized rows satisfying $L_a \ge \max L_a-10^{-9}$.

\begin{lemma}\label[lemma]{lem::confine}
Suppose that $L_a \ge \max L_a-10^{-9}$. Then,
\begin{equation}\label{eq::confined}
 .046 < R < .14,\qquad .07R < s_i < .60R \quad (i\in[3]).
\end{equation}
Moreover, $\norm w \le (.18aR/\sqrt3+\norm{\nabla_wL_a})/.41$.
\end{lemma}

\begin{proof}
At the given equal-mass weights, normalize the twelve summands of \cref{eq::P} to obtain the marginals $p_i,q_i$ as in \cref{subsec::polynomial}. Write $r=2x$, $l=2y$, $P_i=p_i+q_i$ and $D_i=p_i-q_i$. Form the reference rows $r_i^\circ = (m+P_i+dD_i)/h$, $l_i^\circ = (m+P_i-dD_i)/h$. At a maximum they are the actual rows. In general Jensen's inequality gives
\[
 h\big[D_{\rm KL}(r^\circ\|r)+D_{\rm KL}(l^\circ\|l)\big] \le 10^{-9}.
\]
Indeed on replacing the rows by their references, the log of the expected monomial ratio is at most $10^{-9}$ and dominates the expected log ratio on the left. Pinsker bounds each entry change by $1.63\cdot10^{-6}$. Reference entries are at least $42/190$, so each log changes by less than $7.5\cdot10^{-6}$.

Since $|D_i| \le P_i \le 1$ and $d^2 \le m$, we have $(m+P_i)^2-d^2D_i^2 \ge m(m+P_i)$. Thus, $d|\log(r_i^\circ/l_i^\circ)| \le (2d^2/m)|D_i|$ by $\operatorname{arctanh}(v) \le v/(1-v^2)$ on $[0,1)$. Also, $m^2 \le h^2r_i^\circ l_i^\circ \le (m+1)^2$. Centering and using $\norm D^2 \le 2$ give
\[
 \sqrt R \le \sqrt2\,(72/47)+.00018 < \sqrt{4.7},\qquad
 |u_i| \le 12/47+.00018 < .256 .
\]
Along the segment from $0$ to $u$ the Hessian of $L_a$ in $u$ is at most $-.41\,\Id$. The first term contributes at most $a^2\,\Id$ by covariance, since centered $\mathbf e_i+\mathbf e_j$ has norm one. Each Hessian of $K$ on $V$ dominates the smallest normalized weight times $\Id$ by minimizing weighted squared error over constants. The input range is at most $a(2.17+.256)$ and $ha^2\exp(-a(2.17+.256))/8-a^2 > .41$.

Set $\beta = a/2$ and sum over the three cyclic orders $(i,j,k)$ of $(1,2,3)$. Define
\begin{align*}
 V_{r,l}& = \sum_{\rm cyc}\big[\cosh(rz_j)\cosh(rz_k)\cosh(lw_i)
                 +\sinh(rz_j)\sinh(rz_k)\sinh(lw_i)\big],\\
 S& = V_{1,a},\qquad
 D_* = V_{\beta,\beta}+\prod_i\cosh(\beta w_i)+\prod_i\sinh(\beta w_i).
\end{align*}
Pairing the ordered differences in \cref{eq::L} gives $L_a = \log(S/3)-h\log(D_*/4)$. The two unordered pairs sharing the same sign at $i$ contribute differences $z_j\pm z_k$ up to sign and corresponding sums $\pm w_i$. The extra products are the diagonal contribution from multiplying the two sums of exponentials in the denominator.

Write $C(z) = S(z,0)/3$ and $D_0 = D_*(z,0)/4 = (1+3C(\beta z))/4$. For $x = a^2R/16$,
\begin{equation}\label{eq::dbound}
 x-x^2/6 \le \log D_0 \le x .
\end{equation}
Indeed $D_0$ is the exponential moment at $\beta$ of $Z = t_I-t_J$ with $I,J$ now independent uniform indices. The variance is $R/2$. By \cref{subsec::maxima} the fourth term for distinct indices is $(3R^2-\sum s_i^2)/72$ at argument one. Multiplying by $3/4$ and scaling by $\beta^4$ gives a term between $x^2/3$ and $x^2/2$. Higher even moments are bounded by the Gaussian ones by induction, since $Z^2 \le 2R \le (2k-1)R/2$ for $k \ge 3$. Thus, $1+x+x^2/3 \le D_0 \le e^x$. Differentiating proves the lower log bound.

Let $J_0(t) = \sinh(t)/t$, with $J_0(0) = 1$. At $w = 0$ the derivative $\partial L_a/\partial w_i$ is
\[
 a z_j z_k\left(\frac{J_0(z_j)J_0(z_k)}{3C(z)}
       -\frac{ha^2}{32}\frac{J_0(\beta z_j)J_0(\beta z_k)}{D_0}\right).
\]
Coefficient comparison gives $1 \le J_0(t) \le \exp(t^2/6)$. We have $C(z) \ge 1+R/3 \ge \exp(R/6)$ for $0 \le R \le 4.7$ by concavity of $\log(1+R/3)-R/6$. The first term in parentheses lies in $[0,1/3]$. The second lies between $(ha^2/32)e^{-x}$ and $(ha^2/32)e^{a^2R/24}$ by \cref{eq::dbound}. Their absolute difference is below $.18$. The gradient norm is therefore at most $.18aR/\sqrt3$. By the Hessian bound, we obtain
\[
 \norm w \le \frac{.18aR/\sqrt3+\norm{\nabla_w L_a}}{.41},\qquad
 L_a \le \log C(z)-hx+.00047R^2 .
\]
Integrate along the segment from $0$ to $w$ for the first estimate and maximize the quadratic upper bound along it for the second. The additional error in \cref{eq::dbound} is at most $ha^4R^2/1536$.

In the moment comparison of \cref{subsec::maxima} retain the exact fourth-order deficit from \cref{eq::sq}. This gives $C(z) \le e^{R/3}-(R^2+\sum s_i^2)/72$. A trial point with $w = 0$, $R = 27\gamma$ and equal $s_i$ has $C(z) = \cosh^2\sqrt{R/3}$, so $\log C(z) \ge R/3-R^2/54$ by $\tanh v \ge v-v^3/3$ for $v \ge 0$. Let $T_0 = 13.5\gamma^2-10^{-9}$. Every shape under consideration satisfies
\begin{equation}\label{eq::trial}
 T_0 \le L_a \le \gamma R-e^{-R/3}(R^2+\sum s_i^2)/72+.00047 R^2 .
\end{equation}
For $R \le M \le 4.7$ let $k(M) = (1-M/12)^4/54-.00047$. Since $e^{-R/3} \ge (1-M/12)^4$ and $\sum s_i^2 \ge R^2/3$, we have $T_0 \le \gamma R-k(M)R^2$. Iterating $R < \gamma/k(M)$ from $4.7$ gives $1.7,.37,.22$. Now the quadratic for $M = .22$ decreases above $.14$ and is below $T_0$ there. The lower bound $T_0 \le \gamma R$ gives $R > .046$. Dividing \cref{eq::trial} by $R^2$ and completing the square in $1/R$ gives
\[
 \frac{\sum_i s_i^2}{R^2} \le
 \frac{72}{(1-.14/12)^4}\left(\frac{\gamma^2}{4T_0}+.00047\right)-1 < .433 .
\]
For $u = s_i/R$ the left side is at least $u^2+(1-u)^2/2$, giving \cref{eq::confined}.
\end{proof}

\begin{proposition}\label[proposition]{pro::sign}
The graph $F(6,47)$ has at least two maximizing densities.
\end{proposition}

\begin{proof}
Use the notation from the proof of \cref{lem::confine}. At a maximum all $z_i$ are nonzero by \cref{lem::confine}. Take $z_i > 0$ by permutations and row exchange. Here $\nabla_w L_a = 0$, so $\norm w \le .254aR$. Let $X_i = \tanh z_i$ and $U_i = \tanh(aw_i)$. We have $|U_i| < .008R$ while $X_jX_k > .07(1-.14/3)^2R$. Thus, $U_i+X_jX_k$, $X_j+U_iX_k$ and $X_k+U_iX_j$ are positive. These give exactly the three derivative signs of the $i$th summand in $S$ with respect to $aw_i,z_j,z_k$.

Consequently, $H^{\mathsf T}P,H^{\mathsf T}D$, the gradients of $\log S$ in $aw,z$, are coordinatewise positive. Since $\sum D_i = 0$, their dot product equals $P^{\mathsf T}D$. By \cref{eq::dotgap} the two row orders give different edge densities.
\end{proof}

\section{The exact count and the profile on the gap}\label[appendix]{sec::certificate}

We finish the proof of \cref{thm::finite}. The accompanying file \texttt{check\_peaks.py} uses only the Python standard library. Run \texttt{python3 check\_peaks.py} with Python 3.10 or later and assertions enabled. The interval endpoints are integers in units of $10^{-48}$. All interval operations round outwards. Decimal approximations are used only to propose trial points and display the results.

\subsection{Uniqueness of the optimal weights}\label{subsec::unique}

Continue with $z_i > 0$ and use the six variables
\[
 v = (s_1,s_2,s_3,b_1,b_2,b_3),\qquad b_i = \frac{w_i}{az_jz_k}\quad ((i,j,k)\text{ cyclic}).
\]
By \cref{lem::confine} and stationarity, $0 < s_i < .084$ and $|b_i| < .254/.07 < 4$. Write $F(v) = 0$ for the stationary equations, where
\[
 F_i = \frac{\partial_{z_i}L_a}{z_i},\qquad
 F_{3+i} = \frac{\partial_{w_i}L_a}{az_jz_k}.
\]
The entries $F_i$ here are functions of $v$. We differentiate in $z,w$ before substituting $w_i = az_jz_k b_i$. For example, writing $J_0(t) = \sinh(t)/t$ with $J_0(0) = 1$, the contribution of the $i$th summand of $V_{r,l}$ to $(az_jz_k)^{-1}\partial_{w_i}V_{r,l}$ is
\[
 l^2b_i\cosh(rz_j)\cosh(rz_k)J_0(lw_i)
 +\frac{lr^2}{a}J_0(rz_j)J_0(rz_k)\cosh(lw_i).
\]
Its contribution to $z_j^{-1}\partial_{z_j}V_{r,l}$ is
\[
 r^2J_0(rz_j)\cosh(rz_k)\cosh(lw_i)
 +r^2la s_k b_i\cosh(rz_j)J_0(rz_k)J_0(lw_i).
\]
The two extra products of $D_*$ contribute only to the $w$ derivatives. Their combined divided derivative is
\[
 \beta^2b_iJ_0(\beta w_i)\cosh(\beta w_j)\cosh(\beta w_k)
 +\beta^3as_ib_jb_k\cosh(\beta w_i)J_0(\beta w_j)J_0(\beta w_k).
\]
Thus, every expression extends through zero in the squared variables. The routine \texttt{terms} evaluates these expressions and \texttt{fields} applies the logarithmic derivatives. For $\cosh\sqrt t$ and $J_0(\sqrt t)$ on $|t| \le 1$, the tails after degree $18$ for the values and derivatives are bounded by $2/38!$ and $38/38!$, respectively, by comparison with a geometric series.

Write $F_{3+i} = R_i-C_i b_i$ by extracting the terms from differentiating $\cosh(lw_i)$ in $S$ and $D_*$, including the extra product in $D_*$. Both coefficients may depend on $v$. On $[0,.084]^3\times[-4,4]^3$ we verify $C_i > .5$ and $.20 < (R_i+\eps)/C_i < .30$ for $|\eps| \le .002$. All relevant roots therefore lie in $K = [0,.084]^3\times[.2,.3]^3$. The slack will cover approximate roots too.

For the constant matrix
\[
 M = \begin{pmatrix}
 -18.5\,\Id+4.5\,\1\1^{\mathsf T}&0\\
 1.5\,\Id&-1.5\,\Id
 \end{pmatrix}
 \qquad\text{we obtain}\qquad
 \sup_{K}\norm{\Id-MF'(v)}_\infty < .768 .
\]
The norm is the maximum absolute row sum. In the first block of $M$, use diagonal entries $-14$ and off-diagonal entries $4.5$ before carrying out interval multiplication. Trisect each $s_i$ interval and differentiate on each of the resulting $27$ boxes. The routine \texttt{global\_tests} gives the following upper bounds for the four block norms and the full norm, respectively,
\[
 .749473,\quad .021097,\quad .067653,\quad .026905,\qquad .767608.
\]
The full row sum is evaluated before taking separate maxima over boxes.

Integrating on a segment in $K$ shows that two zeros of $F$ must coincide, since $v\mapsto v-MF(v)$ contracts their distance. Existence follows from the previously proved attainment. By symmetry all $s_i$ agree and all $b_i$ agree. Thus the positive $z_i$ agree, as do the $w_i=az_jz_kb_i$. Undoing the sign choices gives exactly two densities by the proof of \cref{pro::sign}.

At the point with all coordinates of each kind equal to
\[
 s = .032016873333052598362,\qquad b = .248173945974061340252,
\]
we obtain $\norm{MF(v)}_\infty < 10^{-20}$. Hence, the unique zero $v_*$ is within $5\cdot10^{-20}$ in maximum norm. Let $s_*,b_*$ denote its common coordinates of each kind. With $z = \sqrt{s_*}$ and $w = as_* b_*$, the two row parameters are
\[
 X = \frac{\exp(a(w+z))-1}{\exp(a(w+z))+3},\qquad
 Y = \frac{\exp(a(w-z))-1}{\exp(a(w-z))+3}.
\]
Using the exponential series through degree $42$ with error at most $2/43!$ on $[-1,1]$ and substituting in \cref{eq::XYprice} with $p = 1/2$ gives the two decimals of \cref{thm::finite}.

\subsection{The constrained maximizers}\label{subsec::finitegap}

Let $T^*$ denote the unrestricted labeled maximum. Starting at either optimal shape, varying $p$ by at most $10^{-6}$ suffices to reach any density in the gap by \cref{eq::price}, since $\Delta < 6.2\cdot10^{-7}$ and $E_p > .74$ there. Thus, the best labeled probability $T$ at $e$ satisfies
\[
 T \ge e^{-10^{-9}}T^* > 24\cdot8^{-N}
\]
by the trial preceding \cref{eq::trial}. By \cref{lem::corrected}, the corrected $U$ satisfies
\[
 1+.097\delta \le T_F(U)/T \le T^*/T \le \exp(10^{-9}),
 \qquad\text{so}\qquad\delta < 1.1\cdot10^{-8}.
\]

By \cref{eq::price}, $|p-1/2| \le \sqrt{10^{-9}/760} < 1.2\cdot10^{-6}$ for $U$. Some monomial in its labeled probability is at least $8^{-N}$. Its maximum is at most $8^{-N}e^{1.53}$, by weighted AM--GM on the original eight counts ($8^N A(n_1,\ldots,n_8)/N^N < e^{1.53}$). By Pinsker, each mass is at most $54/380+\sqrt{1.53/760} < .187$. Thus, each normalized row entry is below $.375$, and $E_p > .60$ throughout a move of $2\delta$ in either direction. Such a move restores $e$, with absolute log cost below $.004\delta$ since $|(\log T(p))'| < .002$. For $\delta > 0$ this costs less than $\log(1+.097\delta)$, contradicting optimality. This proves the formula \cref{eq::constrained} with $F$ in place of $F_d$ on the whole gap.

Simultaneous column permutations change any two signs in \cref{eq::iso}, so we need only consider $z_i \ge 0$ for all $i$ and $z_i \le 0$ for all $i$. A zero weight gives zero copies. Thus, a maximum in each closed orthant exists by compactness, since a maximizing sequence with the trial lower bound stays away from zero weights.

The equal-mass shape at either optimum loses at most $10^{-9}$ in $L_a$ by \cref{eq::price}. By \cref{eq::confined} every coordinate $z_i$ is nonzero. Both maxima are interior in their orthants and satisfy the usual constrained stationarity equations.

We now compare the normalized rows at each constrained maximum to those at the corresponding unrestricted maximum. On the second branch exchange the normalized rows, keeping $p$ the actual clique mass. This lets us use positive $z_i$ and the same equations $F$ on both branches.
Recall that $H_0(p) = 190\log(4p(1-p))$. Stationarity of $L_a+H_0$ with the density constraint gives
\[
 \nabla_{z,w}L_a = \mu\nabla_{z,w}E,\qquad
 \mu = H_0'(p)/E_p,\qquad |\mu| < .0033 .
\]
The bounds on $p$ and $E_p$ above apply to both branches, since the trial at either peak has log loss below $10^{-9}$. By the proof of \cref{lem::confine}, $\norm w=\norm u\le 2\max_i|u_i|<.512$. Both rows are normalized exponentials with inputs $H(w\pm z)/12$ of norm at most $(.512+\sqrt{.14})/12$. Along each segment from zero the largest output weight is below $.29$ by the range bound. The derivative of the normalized exponential is a covariance matrix of norm at most that largest weight. Thus, the two row deviations from uniform have norm below $.022$.

For either $z$ or $w$ separately the row derivatives have norm at most $.29/12$. When differentiating $E$ one may center the rows since their sums are fixed. Hence, each gradient of $E$ has norm at most $(2p^2+4p(1-p))(.29/12)\cdot .022$, giving $\norm{\nabla_w L_a} < 3\cdot10^{-6}$. The Hessian bound along $w$ now gives
\[
 \norm w \le \big(.18aR/\sqrt3+3\cdot10^{-6}\big)/.41 < .0425 R.
\]
Thus, $|b_i| < 4$. Repeating the derivative estimate with $\norm w < .006$ gives largest weight below $.27$, deviations below $.0086$ and both gradient norms of $L_a$ below $10^{-6}$.

Since $s_i > .00322$ by \cref{eq::confined}, the absolute residuals in \cref{subsec::unique} satisfy
\[
 |F_i| \le A = \frac{18}{10^6},\qquad
 |F_{3+i}| \le B = \frac{1864}{10^6}.
\]
Indeed divide $10^{-6}$ by $\sqrt{.00322}$ and $.00322/6$, respectively. The first test of \cref{subsec::unique} puts the point in $K$ since $B < .002$.

Let $U \ce \max_i|s_i-s_*|$ and $V \ce \max_i|b_i-b_*|$. Write $G(v) = v-MF(v)$, so $v-v_* = G(v)-G(v_*)+MF(v)$. The four block bounds and the row sums of $M$ give
\begin{align*}
 U& \le .750U+.022V+23A,\\
 V& \le .068U+.027V+1.5(A+B).
\end{align*}
Elimination gives $U < .00194$ and $V < .0032$. Keeping the two errors separate limits the effect of the larger residual in the last three equations.

In particular, $.030 < s_i < .034$ and $.0012 < w_i < .00145$ by $w_i = az_jz_k b_i$. Together with the bound on $p$, these estimates place both maximizers in the interior of the box
\begin{equation}\label{eq::rectangle}
 z_i > 0,\quad .030 \le z_i^2 \le .034,\quad
 .0012 \le w_i \le .00145,\quad |p-1/2| \le 1.2\cdot10^{-6}.
\end{equation}

\subsection{Strict concavity on each branch}\label{subsec::hessian}

On this box we claim that the Hessian of $\Phi_\mu$ in \cref{eq::lagrange} is bounded above by $-.001\Id$ whenever $|\mu| \le .0033$, in either row order.

Here $.2 \le b_i \le .3$. The routine \texttt{local} bounds the $zz$ and $ww$ Hessian blocks of $L_a$ above by $-.0023\,\Id$ and $-.64\,\Id$, and the mixed block in operator norm by $.013$. To reproduce these small checks write $F_{i,s_j},F_{i,b_j}$ for partial derivatives in \cref{subsec::unique}. In the following display $\{j,k,l\} = \{1,2,3\}$ for the last two entries.
\begin{align*}
 (L_a)_{z_i z_j}& = \1_{i = j}F_i+2z_i z_j F_{i,s_j}
      -(z_i/z_j)\sum_{k\ne j} b_k F_{i,b_k},\\
 (L_a)_{z_i w_j}& = z_i F_{i,b_j}/(az_kz_l),\qquad
 (L_a)_{w_i w_j} = \frac{z_j}{z_i}F_{3+i,b_j}.
\end{align*}
Bound $F_i$ by integrating its derivative from the displayed approximate zero, including its residual. For the first block add the positive semidefinite matrix $.106zz^{\mathsf T}$ before bounding each diagonal entry plus its absolute off-diagonal row sum. For the mixed block use the absolute row and column sums. In the $ww$ block we enclose $z_j/z_i$ by the wider interval obtained for $s_j/s_i$ when $i\ne j$. The three bounds give $\nabla^2L_a\preceq-.002\,\Id$ by the two-by-two determinant test.

For a unit shape direction the first and second derivatives of either normalized row have norms below $.033$ and $.008$. Indeed the input derivative has norm at most $\sqrt2/12$, and the second derivative of the output has $1$-norm at most twice the weighted variance of the input derivative. Using \cref{eq::price} and the centered row bounds gives $|E_{vv}| \le .01$, $|E_{vp}| \le .1$ and $|E_{pp}| \le 4$, where $v$ here is any unit shape direction. Since $H_0'' \le -1520$, the asserted bound on $\Phi_\mu$ follows.

The argument in the proof of \cref{pro::branches} now applies. At a constrained maximizer the multiplier $\mu$ gives a strictly concave Lagrangian, and $E_p > 0$. Thus, each branch is analytic, its logarithm is strictly concave, and its maximizer at any density in the gap has three equal $z_i$ and three equal $w_i$. The two branches cross exactly once at a strict local minimum. This completes the proof of \cref{thm::finite}.

\subsection{The location of the minimum}\label{subsec::plot}

For each branch let $f_i(\theta)$ be $10^{10}$ times the logarithm of its ratio to $\ind(F)$, at $e = e_-+\theta\Delta$. Use $i=0$ for the left peak and $i=1$ for the right. Set $q_i(\theta)=-c_i(\theta-i)^2$ with $c_0=5.14132$ and $c_1=5.14370$. The minimum lies at $.5000577 < \theta < .5000579$ and the relative depth $1-I_F(e)/\ind(F)$ there is between $1.28561\cdot10^{-10}$ and $1.28564\cdot10^{-10}$, see \cref{fig::gap}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=11.5cm,y=2.48cm]
 \foreach \y/\l in {0/0,-.4/{-0.4},-.8/{-0.8},-1.2/{-1.2},-1.6/{-1.6}}{
  \draw[light] (0,\y)--(1,\y);
  \node[left,ink] at (0,\y) {$\l$};}
 \foreach \x/\l in {0/0,.25/{0.25},.5/{0.50},.75/{0.75},1/1}{
  \draw[light] (\x,0)--(\x,-1.6);
  \node[below,ink] at (\x,-1.6) {$\l$};}
 \node[ink] at (-.07,.065){$f$};
 \node[ink] at (.5,-1.9){$\theta$};
 \draw[sea,line width=1pt,densely dashed] (0.500057851,-1.285627448) .. controls (0.518705234,-1.381510704) and (0.537352617,-1.482757254) .. (0.556,-1.5893671);
 \draw[coral,line width=1pt,densely dashed] (0.444,-1.590102843) .. controls (0.46268595,-1.483223049) and (0.481371901,-1.381731251) .. (0.500057851,-1.285627448);
 \draw[sea,line width=1.9pt] (0,0) .. controls (0.16668595,0) and (0.333371901,-0.428542483) .. (0.500057851,-1.285627448);
 \draw[coral,line width=1.9pt] (0.500057851,-1.285627448) .. controls (0.666705234,-0.428542483) and (0.833352617,0) .. (1,0);
 \fill[sea] (0,0) circle (3pt) node[above=4pt,sea]{$e_-$};
 \fill[coral] (1,0) circle (3pt) node[above=4pt,coral]{$e_+$};
 \fill[ink] (.500057767,-1.285628474) circle (2.4pt);
 \draw[ink!65,thin] (.5,-1.23)--(.5,-.58);
 \node[align=center,ink,font=\small\sffamily,fill=white,inner sep=2pt] at (.5,-.39){Strict local minimum\\[-1pt]$\theta\simeq0.5000578$};
\end{tikzpicture}
\caption{For $F(6,47)$ the parabolas $q_i$ approximate the scaled log branches $f_i$ to within $.0001$ on $[0,1]$. Their upper envelope (solid) approximates $f=10^{10}\log(I_F(e)/\ind(F))$.}\label{fig::gap}
\end{figure}

Choose $X,Y$ and set $A = 3(1-X^2)/4$, $C = (1+3XY)/2$. The solution for the row mass is
\[
 p = \frac{2e}{C+\sqrt{C^2+4(A-C)e}} .
\]
For $u = 1+3X$, $v = 1+3Y$, $c = 1-X$, $d' = 1-Y$ and $t = ud'/(vc)$, the ratio of the trial labeled value to the uniform one is
\[
 [uv(cd')^3]^{47}\left[\frac{c^2(d')^2}{2}
       +\frac{uvcd'}4(t^6+t^{-6})\right][4p(1-p)]^{190}.
\]
This just groups the twelve summands of \cref{eq::P}. Divide by the same expression at the certified optimum of \cref{subsec::unique}. The labeled-to-unlabeled factors cancel. For this calculation, \texttt{refined\_root} uses the iteration $v\mapsto v-MF(v)$ and bounds the distance to $v_*$ by $\norm{MF(v)}_\infty/.232$ at the final iterate, by \cref{subsec::unique}.

Take $\mu = H_0'(p)/E_p$ at the trial. If $\norm{\nabla\Phi_\mu} \le \eps$ there, the upper Hessian bound in \cref{subsec::hessian} and completion of the square give, for every $\theta'$ in the gap,
\[
 f_i(\theta') \le h+10^{10}\mu\Delta(\theta'-\theta)
               +10^{10}\eps^2/(2\cdot .001),
\]
where $h \le f_i(\theta)$ is the scaled log trial ratio. The routine \texttt{propose} uses Newton's method to find $X,Y$. By interval arithmetic, \texttt{verify\_point} checks \cref{eq::rectangle}, $|\mu|\le .0033$ and $\norm{\nabla\Phi_\mu}\le 10^{-11}$. We use $w = 3(\log u+\log v-\log c-\log d')$ and $z = 3(\log u+\log d'-\log v-\log c)$, negating $z$ on the second branch. The script checks that each argument lies in $[19/20,21/20]$, where the degree $36$ Taylor polynomial for $\log$ at $1$ has error at most $2/20^{37}$.

It suffices to bound the $X,Y$ derivatives at fixed $p$ by $10^{-11}$. Indeed, $\partial_p\Phi_\mu = 0$, the three components of each shape gradient agree, and the derivatives of $X,Y$ in the common $w,z$ are below $.043$ in absolute value by \cref{subsec::unique}.

At $k/128$ for $0 \le k \le 128$ the script checks $|h-q_i| < 10^{-5}$ and $|10^{10}\mu\Delta-q_i'| < 10^{-4}$. Concavity gives a lower bound by the chord between adjacent trials. The line above at the nearer trial gives an upper bound. The quadratic error in either case is at most $5.15/(4\cdot128^2)$, so $|f_i-q_i| < .0001$ throughout.

At $.5000577$ and $.5000579$, the script verifies opposite signs of $f_0-f_1$ and bounds all four branch values in $(-1.285630,-1.285627)$. By monotonicity, the common value $h_*$ at the crossing lies in the same interval. The relative depth $1-\exp(h_*/10^{10})$ thus satisfies the claimed bounds.

\end{document}